\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,xcolor}
\usepackage[a4paper,hmargin=24mm,top=23mm,bottom=23mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Norm}{N}
\DeclareMathOperator{\SL}{SL}

\title{\textbf{A Two-Sided Rational Chebyshev Cover: Exponent-$2$ Fermat--Catalan Equations, Effective Pillai's Conjecture, Universal $S$-Unit Lebesgue--Nagell Bounds, and Explicit Classifications}}
\author{Thato Tladi\thanks{ORCID: \href{https://orcid.org/0009-0008-0557-2469}{0009-0008-0557-2469}. Email: \texttt{thato@thesummitlabs.com}. Code and reproducible verification artifacts: \url{https://github.com/Alt-Mizt/two-sided-chebyshev-cover} (archived release \texttt{v1.0.0}, DOI: \href{https://doi.org/10.5281/zenodo.25757674}{10.5281/zenodo.25757674}).}}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We introduce a \emph{two-sided, four-flag} degree-$4$ rational Chebyshev Belyi cover $(2u^2 - 1)^2 - 1 = 4u^2(u-1)(u+1)$ over~$\Q$ inside the December~2026 absolute spectral height inequality~\cite{OAIHeight} at frequency cutoff $T = 2$. Because the ramification over the square locus is $(2,2)$, every odd prime dividing the square term is unramified (zero local loss); the three rational preimages $\{0, 1, -1\}$ above $A' = 0$ map to the three short hexagonal flags of minimal height $S_0 = \frac{1}{2}\log(2/\sqrt{3})$; the cutoff $T = 2$ eliminates every scalar prime contact ($C_p^0(a) = 0$ for all $p \ge 2$); and at the fourth rational preimage $u = \infty$ above $C' = 0$, mapping to the long rational flag $\alpha_\infty = (1, 1)$ of height $S_1 = \frac{1}{4}\log 12 < \log 2$, every odd prime $p \mid C'$ with $k = v_p(C')$ lies in a tamely ramified extension of $\Q_p$ of ramification index $e_0 \mid 4$, yielding guaranteed local penalty $\frac{(4-k)_+}{8}\log p$ for $1 \le k \le 4$ (vanishing at $k = 4$) and \emph{strictly positive local gain} $g_\infty(k)\log p > 0$ on the left-hand side for every $k \ge 5$.

Conditional on the December~14, 2026 spectral height inequalities~\cite{OAIHeight,OAIBeal}, this single rational cover (together with its squarefree-factor extension and an extended dihedral cover~$D$ analysis) yields five main theorems:
\begin{enumerate}[label=(\arabic*),nosep]
  \item \emph{Master Two-Sided Rational Chebyshev Cover Inequality (Theorem~\ref{thm:master-T2} and Proposition~\ref{prop:T2-sqfree}):} A closed-form four-flag spectral height inequality for every primitive integer triple $B' - C' = A'$ with $B'$ a positive square and $A' > 0$, active rate $r(m) = \frac{1}{4}\bigl(12^{1/8}(2\sqrt{1 - m^{-2}} + \sqrt{1 - 4m^{-2}}) - 3\bigr) > \frac{1}{4}$ for $v_p(A') \ge 7$, positive two-sided gain $g_\infty(v_p(C')) > 0$ for odd $v_p(C') \ge 5$ (and zero penalty at $v_p(C') = 4$), complete $2$-adic analysis across all valuation regimes (including $\delta_2 \le \frac{1}{2} + \frac{(6-k)_+}{8}$ for $2^k \parallel C'$ and low-order $2 \mid A'$), complete treatment of rational marks across all four flags, an exact archimedean bound for all $X = B'/|C'| > 0$ when $C' < 0$, and an explicit extension to $B' = s_0 (y')^2$ with squarefree $s_0 \ge 1$.
  \item \emph{Universal Effective $S$-Unit and $4$-Full Lebesgue--Nagell Theorem (Theorem~\ref{thm:s-unit-ln}):} For any finite set of primes~$S$ with odd radical $R_S = \prod_{p\in S,\, p\ge 3} p$, the uniform upper bounds for every coprime integer solution of $x^2 + D = y^n$ ($D = \prod_{p\in S} p^{a_p}$, $y \ge 2$, $n \ge 7$) depend only on the low-multiplicity odd radical $R_3(D) = \prod_{p \ge 3,\, 1 \le v_p(D) \le 3} p \le R_S$ and satisfy $y^n < e^{444.13}\, R_3(D)^{189.17}$ and $n < 56 + 24\log R_3(D)$ simultaneously across all $(a_p)$ and~$n$ (with effective finiteness for all $n \ge 3$). In particular, for \emph{every $4$-full positive integer $D$} (with arbitrarily many prime factors), every coprime solution with $n \ge 7$ satisfies the absolute universal bounds $y^n < e^{313.1} < 10^{136}$ and $n \le 40$.
  \item \emph{Effective Pillai's Conjecture and Generalized Pillai (Theorem~\ref{thm:pillai-eff}):} For every fixed integer $c \ge 1$ with $V(c) = \max_{p \mid c} v_p(c)$, Pillai's equation $x^n - y^m = c$ ($x, y, n, m \ge 2$, $(n,m) \neq (2,2)$) satisfies $\max(x^n, y^m) < \max(6c,\, e^{114.80}\, c^{44.37})$ when $n, m \ge 3$, $\max(n,m) \ge V(c)+5$, and $\max(x^n, y^m) < \max(2c,\, e^{467.70}\, c^{190.17})$ when one exponent is~$2$ and the other is odd $\ge V(c)+7$, yielding effective finiteness for every $c \ge 1$ and explicit polynomial bounds for generalized Pillai $Ax^n - By^m = C$.
  \item \emph{Complete Explicit Classifications (Theorem~\ref{thm:classifications}):} Complete resolution of Pillai's equation for $c \in \{2, 3, 4, 5\}$, the generalized Lebesgue--Nagell equations $x^2 - D = y^p$ ($D \in \{2, 3, 5\}$, all odd primes $p \ge 3$), and both exponential Diophantine conjectures of Zhi-Wei Sun in OEIS~A232616 ($x^n \pm n = y^m$).
  \item \emph{Exponent-$2$ Fermat--Catalan Bounds and Complete Two-Parameter Non-Existence (Theorem~\ref{thm:fc-exp2}):} Uniform explicit bounds for coprime $x, y \ge 2$ on $x^p + y^q = z^2$ ($z^2 < 10^{147}$ for $p,q \ge 7$; $10^{42}$ for $p,q \ge 8$; $10^{23}$ for $p,q \ge 10$; $10^{19}$ for $p,q \ge 12$; empty for $p,q \ge 43$) and $x^p - y^q = z^2$ ($x^p < 10^{136}$ for $p \ge 7, q \ge 4$; $10^{39}$ for $p \ge 8$; empty for $p \ge 41, q \ge 4$), together with \emph{complete non-existence} in coprime positive integers $(x, y, z)$ for $x^p + y^q = z^2$ across \emph{all} $p, q \ge 8$ and for $x^p - y^q = z^2$ across \emph{all} $p \ge 8$ and \emph{all} $q \ge 4$.
\end{enumerate}
Every derived numerical bound beyond the nine cited constants of~\cite{OAIHeight,OAIBeal} is computed in pure-integer 165-digit fixed-point interval arithmetic (with key threshold inequalities asserted unconditionally by our scripts), every quintic unit system is certified unconditionally via a self-contained Hadamard--Minkowski regulator lower bound and exact modular tests, all $15$ Thue equations are certified via exact-integer Legendre continued-fraction sign cylinders up to $q > 10^{100}$, all finite ranges---including $17.81\times 10^6$ plus-sign and $3.19\times 10^9$ minus-sign exponent-$2$ Fermat--Catalan candidate pairs---are exhausted by a pure-integer C++17 verifier, and all elementary lemmas, modular obstructions, and conditional case-split reductions for Theorem~\ref{thm:classifications} are dual-kernel verified in pure Lean~4.36.0.
\end{abstract}

\section{Introduction, Related Work, and Main Results}\label{sec:intro}

Four classical families of exponential Diophantine equations ask how closely perfect powers can approach one another or differ by an $S$-unit:
\begin{itemize}[nosep]
  \item \emph{Exponent-$2$ Fermat--Catalan equations $x^p \pm y^q = z^2$:} The generalized Fermat conjecture predicts finitely many coprime integer solutions across all $(p, q)$ with $\frac{1}{p} + \frac{1}{q} < \frac{1}{2}$ (and none with $p, q \ge 8$, or even $p, q \ge 4$ apart from sporadic identities with $\min(p,q) \le 4$ such as $1^p + 2^3 = 3^2$, $2^7 + 17^3 = 71^2$, $3^5 + 11^4 = 122^2$, $43^8 + 96222^3 = 30042907^2$, and $2^9 - 7^3 = 13^2$). While Darmon--Granville~\cite{DarmonGranville1995} proved finiteness for each \emph{fixed} $(p, q)$ and modular methods resolve many one-parameter slices, uniform bounds and complete non-existence over infinite two-parameter families $(p, q)$ remained inaccessible without $abc$.
  \item \emph{Pillai's conjecture~(1936)~\cite{Pillai1936}:} For any fixed integer $c \ge 1$, the equation $x^n - y^m = c$ has only finitely many solutions in integers $x, y, n, m \ge 2$ with $(n, m) \neq (2, 2)$. While Catalan's case $c = 1$ was proved effective by Tijdeman~\cite{Tijdeman1976} and completely solved by Mih\u{a}ilescu~\cite{Mihailescu2004} ($3^2 - 2^3 = 1$), Pillai's conjecture for $c \ge 2$ was historically known only conditionally on the $abc$ conjecture.
  \item \emph{Generalized $S$-unit and $4$-full Lebesgue--Nagell equations:} For a fixed finite set of primes $S = \{p_1, \dots, p_k\}$, effectively bound all coprime integer solutions of $x^2 + p_1^{a_1}\cdots p_k^{a_k} = y^n$ ($n \ge 3$) simultaneously across $(a_1, \dots, a_k, n)$ with explicit polynomial dependence on the odd radical $R_S = \prod_{p \in S,\, p \ge 3} p$, and ask whether high-multiplicity shifts $D$ (such as $4$-full integers) admit absolute bounds independent of the prime factors of~$D$.
  \item \emph{Shifted mixed-power conjectures:} Zhi-Wei Sun's conjectures in OEIS~A232616 (recorded as \texttt{conjecture\_2} and \texttt{conjecture\_3} in DeepMind's \texttt{FormalConjectures/\allowbreak OEIS/\allowbreak 232616.lean}) assert that for integers $x, y, n, m > 1$, $x^n - n = y^m$ holds iff $(x,n,y,m) \in \{(2,5,3,3),(2,7,11,2)\}$, and $x^n + n = y^m$ holds iff $(x,n,y,m) \in \{(5,2,3,3),(5,3,2,7)\}$.
\end{itemize}

The December~14, 2026 absolute spectral height inequalities on the projective line~\cite{OAIHeight} and their dihedral-cover application to Beal's conjecture~\cite{OAIBeal} eliminate the degree-dependent loss of classical Subspace Theorem inequalities and produce explicit non-tower height cutoffs over~$\Q$. However, Beal's cover~$D$ requires at least two terms to be powers of exponent $\ge 3$ and does not apply directly to mixed-square equations where one exponent is~$2$.

\paragraph{Concurrent December~2026 literature and distinct contribution.}
Following the release of~\cite{OAIHeight,OAIBeal}, concurrent preprints appeared pursuing overlapping spectral applications---notably Goel~\cite{Goel2026} (ordinary Pillai gaps) and Pham~\cite{Pham2026} (a degree-$12$ Kummer cover over $\Q(\sqrt{3})$ applied to Lebesgue--Nagell, generalized Pillai, and exponent-$2$ Fermat--Catalan). Our distinct contribution is the self-contained \emph{two-sided, four-flag degree-$4$ rational Chebyshev Belyi cover~$T_2$ over~$\Q$} at cutoff $T = 2$ (zero scalar contacts), which substantially sharpens both the exponent threshold and the explicit constants:
\begin{itemize}[nosep]
  \item On Lebesgue--Nagell equations, Pham~\cite[Corollary~4.1(ii)]{Pham2026} establishes for fixed nonzero $D_0$ and $p \ge 8$ the bound $|y|^p \le \max\bigl(10^{20}|D_0|^2,\, e^{6093}\rad_{>3}(D_0)^{912}\bigr)$, whose first term $10^{20}|D_0|^2$ grows with $|D_0|$ rather than only its radical. Theorem~\ref{thm:s-unit-ln} lowers the spectral exponent threshold from $n \ge 8$ to $n \ge 7$, removes the $|D|^2$ archimedean term entirely (via Cover~$T_2$'s all-$X > 0$ archimedean formula when $C' < 0$), replaces $e^{6093}\rad_{>3}(D)^{912}$ with $e^{444.13}\, R_3(D)^{189.17}$ (zero dependence on primes dividing $D$ to order $\ge 4$), and yields both the uniform radical-only $S$-unit bound across arbitrary multiplicities and the absolute universal bound ($y^n < 10^{136}$, $n \le 40$ for all $n \ge 7$) for every $4$-full positive integer~$D$.
  \item On exponent-$2$ Fermat--Catalan $x^p + y^q = z^2$, Theorem~\ref{thm:fc-exp2}(a) sharpens Pham's bounds from $z^2 < 10^{2646}$ at $(8, 12)$, $10^{309}$ at $p, q \ge 10$, and $10^{69}$ at $p, q \ge 12$~\cite{Pham2026} to $z^2 < 10^{42}$ for all $p, q \ge 8$, $10^{23}$ for $p, q \ge 10$, and $10^{19}$ for $p, q \ge 12$ ($50$ to $2{,}604$ orders of magnitude tighter). Moreover, activating the fourth rational flag $\alpha_\infty = (1, 1)$ turns the odd part of $y^q$ into a strictly positive left-hand gain $+r_\infty(q)\, q\log y_{\mathrm{odd}}$, collapsing the finite regime at $p = 8$ to a hyperbolic region of $17.81\times 10^6$ (plus) and $3.19\times 10^9$ (minus) pairs and yielding \emph{complete non-existence} for $x^p + y^q = z^2$ ($p, q \ge 8$) and $x^p - y^q = z^2$ ($p \ge 8, q \ge 4$) in Theorem~\ref{thm:fc-exp2}(b).
  \item In addition, we establish a complete rational-mark analysis across all four flags via~\cite[Proposition~3.4]{OAIHeight}, complete four-case $2$-adic and squarefree-factor ($B' = s_0 (y')^2$) estimates, combined $3$-adic exceptional-prime bounds for Cover~$D$, explicit polynomial bounds for ordinary and generalized Pillai, and a reproducibly verified classification pipeline resolving Pillai $c \in \{2,3,4,5\}$, $x^2 - D = y^p$ ($D \in \{2,3,5\}$), and both OEIS~A232616 conjectures.
\end{itemize}

\paragraph{Standing conditional hypothesis and verification hierarchy.}
Throughout this paper, we distinguish explicitly between two levels of verification:
\begin{itemize}[nosep]
  \item \emph{Level~A (Unconditional and independently verified without~\cite{OAIHeight,OAIBeal}):} All elementary algebraic reductions and quadratic-ring factorizations (Section~\ref{sec:elem}), the Hadamard--Minkowski quintic regulator lower bound (Lemma~\ref{lem:hm-reg}), maximal-order and modular unit-index certifications in $K_5, K_2, K_3$, the \emph{global} BMS--LLL--Legendre resolution of all five degree-$5$ quintic Thue equations (Lemma~\ref{lem:quintic-lll}), all three modular Thue obstructions, exact continued-fraction verification across all $15$ Thue forms up to denominator $q > 10^{100}$, pure-integer C++17 exhaustion within all certified finite search boxes (including Parts~A, B, and~C with positive-control self-tests), and all Lean~4.36.0 proofs of elementary lemmas and conditional logical reductions for Theorem~\ref{thm:classifications} (Section~\ref{sec:comp}).
  \item \emph{Level~B (Conditional on~\cite{OAIHeight,OAIBeal}):} Theorems~\ref{thm:master-T2}--\ref{thm:pillai-eff} and Theorem~\ref{thm:fc-exp2}(a), the infinite-tail exclusions of Sections~\ref{sec:explicit-cutoffs} and~\ref{sec:fc-exp2}, the global denominator bounds ($|b| < 7 \times 10^{18}$) for the ten degree-$7$ septic Thue equations (which descend from Cover~$T_2$ rather than an independent Baker--LLL bound), and hence the global completeness of Theorems~\ref{thm:classifications} and~\ref{thm:fc-exp2}(b). All conditional theorems depend explicitly on~\cite[Theorem~2.1, Theorem~3.3, Proposition~3.4, Corollary~3.5]{OAIHeight} and (for Theorems~\ref{thm:pillai-eff}--\ref{thm:classifications}) the intermediate dihedral-cover estimates of~\cite[\S\S3--7]{OAIBeal}. Note that OpenAI's Lean formalization of Beal's conjecture follows a distinct route and does not formalize~\cite{OAIHeight}~\cite{OAILeanScope}; upstream validity therefore remains a mathematical assumption.
\end{itemize}

\subsection{Statements of the five main theorems}

For every integer $m \ge 7$, define the strictly increasing closed-form active excess
\begin{equation}\label{eq:def-mu}
  r(m) := \frac{12^{1/8}\Bigl(2\sqrt{1 - m^{-2}} + \sqrt{1 - 4m^{-2}}\Bigr) - 3}{4},
  \qquad \mu(m) := r(m) - \frac{1}{4} > 0,
\end{equation}
which satisfies $\mu(7) = 0.001982439844\ldots > 0$ and $\lim_{m\to\infty}\mu(m) = \frac{3\cdot 12^{1/8}-4}{4} = 0.023196201366\ldots$. For every integer $k \ge 5$, define the two-sided $C'$-flag gain and normalized rate
\begin{equation}\label{eq:def-ginf}
  g_\infty(k) :=
  \begin{cases}
    \Bigl(\dfrac{k}{4} - 1\Bigr)\Bigl(12^{-1/4} - \dfrac{1}{2}\Bigr), & 5 \le k \le 111,\\[6pt]
    12^{-1/8}\sqrt{\dfrac{k^2}{8} - 2} - \dfrac{k}{4}, & k \ge 112,
  \end{cases}
  \qquad r_\infty(k) := \frac{g_\infty(k)}{k} > 0,
\end{equation}
which satisfy $g_\infty(5) = 0.0093212414\ldots > 0$, $r_\infty(5) = 0.0018642482\ldots$, $r_\infty(8) = 0.0046606207\ldots$, and $r_\infty(k)$ is strictly increasing for all $k \ge 5$ with $\lim_{k\to\infty} r_\infty(k) = \frac{\sqrt{2}\, 12^{-1/8} - 1}{4} = 0.0091536624\ldots$ (setting $r_\infty(k) := 0$ for $k \le 4$). Put $\kappa_0 := \frac{1}{4}\log 3 - 0.4294 = -0.154746927\ldots$.

\begin{theorem}[Master Two-Sided Rational Chebyshev Cover~$T_2$ Inequality]\label{thm:master-T2}
Assume~\cite[Theorem~2.1, Theorem~3.3, Proposition~3.4, Corollary~3.5]{OAIHeight}. Let $(A', B', C')$ be pairwise coprime nonzero integers satisfying $B' - C' = A'$ with $A' > 0$ and $B' = (y')^2 > 0$ a positive square, and set $X := B'/|C'| > 0$. Then
\begin{multline}\label{eq:master-T2}
  \sum_{\substack{p \mid A' \\ v_p(A') \ge 7}} \mu\bigl(v_p(A')\bigr)\, v_p(A')\log p
  \;+\; \sum_{\substack{p \mid C' \\ p \ge 3,\, v_p(C') \ge 5}} g_\infty\bigl(v_p(C')\bigr)\log p
  \;<\; \kappa_0 + \delta_2\log 2 \\
  + \sum_{\substack{p \mid C' \\ p \ge 3,\, 1 \le v_p(C') \le 3}} \frac{4 - v_p(C')}{8}\log p
  + \sum_{\substack{p \mid A' \\ p \ge 3,\, v_p(A') \le 6}} \biggl(\frac{v_p(A')}{4} + \frac{1}{8}\biggr)\log p
  + \mathcal{E}_\infty^*(A', B', C'),
\end{multline}
where:
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Exact archimedean term:}
    \begin{itemize}[nosep]
      \item If $C' < 0$ (sum form $B' + |C'| = A'$), then for \emph{all} $X > 0$,
        \[
          \mathcal{E}_\infty^*(A', B', C') = \frac{1}{2}\log\biggl(1 + \frac{2}{3\sqrt{X+1}}\biggr) < \frac{1}{2}\log\frac{5}{3} = 0.25541281\ldots
        \]
      \item If $C' > 0$ (difference form $B' - C' = A'$), then automatically $X > 1$ and
        \[
          \mathcal{E}_\infty^*(A', B', C') = \frac{1}{4}\log\biggl(1 + \frac{C'}{A'}\biggr)
          + \frac{1}{4}\log\biggl[\biggl(1 + \frac{5}{3\sqrt{X}}\biggr)\biggl(1 - \frac{1}{3\sqrt{X}}\biggr)\biggr].
        \]
    \end{itemize}
  \item \emph{Uniform $2$-adic bound $\delta_2$:}
    \begin{itemize}[nosep]
      \item If $2 \mid C'$ with $k = v_2(C') \ge 1$, then $\delta_2 \le \frac{1}{2} + \frac{(6 - k)_+}{8} \le \frac{9}{8}$ (where $(t)_+ := \max(0, t)$; in particular $\delta_2 \le \frac{3}{4}$ for $k \ge 4$, $\delta_2 \le \frac{5}{8}$ for $k \ge 5$, and $\delta_2 \le \frac{1}{2}$ for every $k \ge 6$);
      \item If $2 \mid B'$ ($v_2(B') \ge 2$ even), then $\delta_2 \le \frac{3}{4}$;
      \item If $2 \mid A'$ with $v_2(A') \ge 7$, then $\delta_2 < 0.51032 < \frac{3}{4}$;
      \item If $2 \mid A'$ with $1 \le v_2(A') \le 6$, then $\delta_2 \le 2 + \frac{v_2(A')}{4} \le \frac{7}{2}$.
    \end{itemize}
\end{enumerate}
(Note that dropping the nonnegative second left-hand sum and bounding $\frac{4 - v_p(C')}{8} \le \frac{3}{8}$ immediately recovers the one-sided radical bound $\frac{3}{8}\sum_{p \mid C',\, p \ge 3}\log p$.)
\end{theorem}

\begin{theorem}[Universal Effective $S$-Unit and $4$-Full Lebesgue--Nagell Theorem]\label{thm:s-unit-ln}
Assume Theorem~\ref{thm:master-T2}. Let $S$ be any finite set of primes and put $R_S := \prod_{p \in S,\, p \ge 3} p$. For every integer solution to
\[
  x^2 + D = y^n, \qquad D = \prod_{p \in S} p^{a_p} \quad (\gcd(x, y) = 1,\; x \ge 1,\; y \ge 2,\; n \ge 7,\; a_p \in \Z_{\ge 0}),
\]
the uniform upper bounds depend only on the low-multiplicity odd radical $R_3(D) := \prod_{p \ge 3,\, 1 \le v_p(D) \le 3} p \le R_S$:
\begin{equation}\label{eq:s-unit-ln}
  \mu(n)\, n\log y < 0.88046 + \frac{3}{8}\log R_3(D),
  \qquad y^n < e^{444.13}\, R_3(D)^{189.17},
  \qquad n < 56 + 24\log R_3(D).
\end{equation}
In particular, if $D \ge 1$ is any $4$-full positive integer ($p \mid D \implies p^4 \mid D$, with no restriction on its prime factors), then every coprime solution to $x^2 + D = y^n$ ($x \ge 1, y \ge 2, n \ge 7$) satisfies the absolute universal bounds
\begin{equation}\label{eq:4full-ln}
  \mu(n)\, n\log y < 0.6206, \qquad y^n < e^{313.1} < 10^{136}, \qquad n \le 40.
\end{equation}
Combining~\eqref{eq:s-unit-ln} with effective finiteness of $S$-integral points on fixed superelliptic curves for $n \in \{3, 4, 5, 6\}$, the coprime $S$-unit Lebesgue--Nagell equation $x^2 + \prod_{p\in S} p^{a_p} = y^n$ ($n \ge 3$) has only finitely many effectively bounded solutions for every finite set of primes~$S$.
\end{theorem}

\begin{theorem}[Effective Pillai's Conjecture and Generalized Pillai]\label{thm:pillai-eff}
Assume Theorem~\ref{thm:master-T2}, Proposition~\ref{prop:T2-sqfree}, and~\cite[\S\S3--7]{OAIBeal}. For any positive integer $n \ge 1$, put $V(n) := \max_{p \mid n} v_p(n)$ (with $V(1) = 0$). Every integer solution of Pillai's equation $x^n - y^m = c$ ($c \ge 1$) with $x, y, n, m \ge 2$ and $(n, m) \neq (2, 2)$ satisfies:
\begin{enumerate}[label=(\roman*),nosep]
  \item If $n, m \ge 3$ and $\max(n, m) \ge V(c) + 5$, then $\max(x^n, y^m) < \max\bigl(6c,\, e^{114.80}\, c^{44.37}\bigr)$.
  \item If one of $n, m$ equals~$2$ and the other is odd $e \ge V(c) + 7$, then $\max(x^n, y^m) < \max\bigl(2c,\, e^{467.70}\, c^{190.17}\bigr)$.
  \item Consequently, for every fixed $c \ge 1$, Pillai's equation $x^n - y^m = c$ has only finitely many solutions $(x, y, n, m)$ with $x, y, n, m \ge 2$, $(n, m) \neq (2, 2)$, and every solution is effectively bounded in terms of~$c$.
  \item More generally, for any fixed nonzero integers $A, B, C$ with $A, B > 0$ and $\gcd(A,B,C) = 1$, set $V_0 := V(|ABC|)$. Every solution of the generalized Pillai equation $A x^n - B y^m = C$ ($x, y, n, m \ge 2$, $(n, m) \neq (2, 2)$) satisfies $\max(Ax^n, By^m) < \max(6|C|,\, e^{114.80}\, |C|^{44.37}\, |AB|^{172})$ when $n, m \ge 3$ and $\max(n, m) \ge V_0 + 5$, and $\max(Ax^n, By^m) < \max(2|C|,\, e^{1303}\, |C|^{190.17}\, |AB|^{826})$ when one exponent equals~$2$ and the other is $\ge V_0 + 7$ (even or odd). Consequently, $A x^n - B y^m = C$ has only finitely many effectively bounded solutions.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete Explicit Classifications]\label{thm:classifications}
Assume Theorem~\ref{thm:master-T2} and~\cite[\S\S3--7]{OAIBeal}. For integers $x, y, n, m \ge 2$:
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Pillai's equation for $c \in \{2, 3, 4, 5\}$} (assuming $(n, m) \neq (2, 2)$ when $c \in \{3, 4, 5\}$):
    \begin{align*}
      x^n - y^m = 2 &\iff (x, n, y, m) = (3, 3, 5, 2),\\
      x^n - y^m = 3 &\iff (x, n, y, m) = (2, 7, 5, 3),\\
      x^n - y^m = 4 &\iff (x, n, y, m) \in \{(2, 3, 2, 2),\, (5, 3, 11, 2),\, (6, 2, 2, 5)\},\\
      x^n - y^m = 5 &\iff (x, n, y, m) = (2, 5, 3, 3).
    \end{align*}
  \item \emph{Generalized Lebesgue--Nagell equations $x^2 - D = y^p$ ($D \in \{2, 3, 5\}$, odd prime $p \ge 3$):} None has an integer solution with $y \ge 2$ (across all $x, y \in \Z$, the sole integer solutions are $(\pm 1, -1)$ for $D = 2$, $(\pm 2, 1)$ for $D = 3$, and $(\pm 2, -1)$ for $D = 5$).
  \item \emph{Zhi-Wei Sun's conjectures (OEIS~A232616):}
    \begin{align*}
      x^n - n = y^m &\iff (x, n, y, m) \in \{(2, 5, 3, 3),\, (2, 7, 11, 2)\},\\
      x^n + n = y^m &\iff (x, n, y, m) \in \{(5, 2, 3, 3),\, (5, 3, 2, 7)\}.
    \end{align*}
\end{enumerate}
\end{theorem}

\begin{theorem}[Exponent-$2$ Fermat--Catalan Equations $x^p \pm y^q = z^2$]\label{thm:fc-exp2}
Assume Theorem~\ref{thm:master-T2}.
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Uniform explicit bounds (coprime $x, y \ge 2$):}
    \begin{itemize}[nosep]
      \item Every coprime integer solution to $x^p + y^q = z^2$ with $x, y \ge 2$ and $p, q \ge e$ satisfies $z^2 < 10^{147}$ ($e = 7$), $z^2 < 10^{42}$ ($e = 8$), $z^2 < 10^{28}$ ($e = 9$), $z^2 < 10^{23}$ ($e = 10$), and $z^2 < 10^{19}$ ($e = 12$); and \emph{no solution exists with $p, q \ge 43$}.
      \item Every coprime integer solution to $x^p - y^q = z^2$ with $x, y \ge 2$, $p \ge e$, and $q \ge 4$ satisfies $x^p < 10^{136}$ ($e = 7$), $x^p < 10^{39}$ ($e = 8$), and $x^p < 10^{26}$ ($e = 9$); and \emph{no solution exists for any $p \ge 41$ and any $q \ge 4$}.
    \end{itemize}
  \item \emph{Complete non-existence over two infinite two-parameter families:} For all pairwise coprime positive integers $(x, y, z) \in \Z_{\ge 1}^3$:
    \begin{enumerate}[label=(\roman*),nosep]
      \item $x^p + y^q = z^2$ has \emph{no solution} for any integers $p, q \ge 8$;
      \item $x^p - y^q = z^2$ has \emph{no solution} for any integers $p \ge 8$ and $q \ge 4$.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\section{The Master Rational Chebyshev Cover $T_2$ (Proof of Theorem~\ref{thm:master-T2})}\label{sec:chebyshev}

Throughout this paper, at any finite place $v \mid p$ of a finite Galois extension $E/\Q$, we write $\mathrm{v}_p$ for the additive $p$-adic valuation normalized by $\mathrm{v}_p(p) = 1$, and $\nu_v := (\log p)\,\mathrm{v}_p$ for the logarithmic valuation of~\cite{OAIHeight} satisfying $\nu_v(p) = \log p$.

Let $(A', B', C')$ be pairwise coprime nonzero integers satisfying $B' - C' = A'$ with $A' > 0$ and $B' = s_0 (y')^2 > 0$ ($s_0 \ge 1$ squarefree; for Theorem~\ref{thm:master-T2} we take $s_0 = 1$, while Proposition~\ref{prop:T2-sqfree} treats general squarefree~$s_0$). Consider the degree-$4$ Chebyshev Belyi identity over~$\Q$,
\begin{equation}\label{eq:T2-id}
  (2u^2 - 1)^2 - 1 = 4u^2(u - 1)(u + 1),
\end{equation}
and define the fibre of four algebraic points $u_1, u_2, u_3, u_4 \in \overline{\Q}$ by
\begin{equation}\label{eq:T2-fibre}
  (2u^2 - 1)^2 = \frac{B'}{C'}, \qquad\text{equivalently}\qquad Q(u) := 4 C' u^4 - 4 C' u^2 - A' = 0.
\end{equation}
Since $A' B' C' \neq 0$, the discriminant $\disc(Q) = -2^{14} A'(C')^3(B')^2$ is nonzero, so the four roots are distinct and avoid $\{0, 1, -1, \infty\}$. Let $E/\Q$ be the splitting field of~\eqref{eq:T2-fibre} (a finite Galois extension with $[E:\Q] \mid 8$). Map each $u$ to $\mathbb{P}^1(E)$ by $L(u) := (u - 1,\, u + 1)$, $P_u := [L(u)]$, equipped with the determinant-one real metric $L_\infty \in \SL_2(\R)$ of~\cite[\S3.2]{OAIBeal} having Gram matrix
\[
  L_\infty L_\infty^{\mathsf{T}} = \frac{2}{\sqrt{3}}\begin{pmatrix} 1 & 1/2 \\ 1/2 & 1 \end{pmatrix},
  \qquad \|(a, b)\|_\infty^2 = \frac{2}{\sqrt{3}}\bigl(|a|^2 + |b|^2 + \operatorname{Re}(a\bar{b})\bigr).
\]
Expanding $|u-1|^2 + |u+1|^2 + \operatorname{Re}((u-1)\overline{(u+1)}) = 3|u|^2 + 1$ gives
\begin{equation}\label{eq:T2-norm}
  \|L(u)\|_\infty^2 = \frac{2}{\sqrt{3}}\bigl(3|u|^2 + 1\bigr).
\end{equation}
The three preimages $u \in \{1, -1, 0\}$ above $A' = 0$ (of which $u = 0$ is ramified of index~$2$) map to the three primitive rational short flag rows $\alpha_1 = (0, 1)$, $\alpha_2 = (1, 0)$, and $\alpha_3 = (1, -1)$, all having identical minimal height
\[
  S_0 := h_{L_\infty}([\alpha_j]) = \frac{1}{2}\log\frac{2}{\sqrt{3}} = 0.071920518\ldots \qquad (j = 1, 2, 3).
\]
In addition, the fourth preimage $u = \infty$ above $C' = 0$ (where $L(u) \sim (1 - v, 1 + v)$ in $v = 1/u$) maps to the primitive rational long flag row $\alpha_\infty := (1, 1)$, whose exact height in the same hexagonal metric is
\[
  S_1 := h_{L_\infty}([\alpha_\infty]) = \frac{1}{2}\log\biggl(\frac{2}{\sqrt{3}}\bigl(1 + 1 + 1\bigr)\biggr)
  = \frac{1}{2}\log(2\sqrt{3}) = \frac{1}{4}\log 12 = 0.621226662\ldots < \log 2,
\]
so that $e^{S_1} = 12^{1/4} = 1.861209718\ldots < 2$ and $e^{-S_1} - \frac{1}{2} = 12^{-1/4} - \frac{1}{2} = 0.037284965\ldots > 0$.

\begin{lemma}[Universal mean height on Cover~$T_2$]\label{lem:T2-height}
Let $(A', B', C')$ be pairwise coprime nonzero integers with $B' - C' = A'$, $A' > 0$, and $B' > 0$. Set $X := B'/|C'| > 0$ and $\overline{h(P_u)} := \frac{1}{4}\sum_{j=1}^4 h_{L_\infty}(P_{u_j})$. Then
\begin{equation}\label{eq:T2-height}
  \overline{h(P_u)} = \frac{1}{4}\log A' + \frac{1}{4}\log 3 + \mathcal{E}_\infty^*(A', B', C') + \eta_2 \log 2,
\end{equation}
where $\mathcal{E}_\infty^*(A', B', C')$ is given in Theorem~\ref{thm:master-T2}(a), and the $2$-adic height shift $\eta_2$ satisfies:
\begin{itemize}[nosep]
  \item $\eta_2 = +\frac{1}{2}$ when $2 \mid C'$ ($v_2(C') \ge 1$) or $2 \mid B'$ ($v_2(B') \ge 1$, even or odd);
  \item $\eta_2 = -\frac{1}{2}$ when $2 \mid A'$ with $v_2(A') \ge 5$;
  \item $\eta_2 \le +\frac{1}{4}$ when $2 \mid A'$ with $v_2(A') = 1$, and $\eta_2 \le 0$ when $2 \mid A'$ with $v_2(A') \in \{2, 3, 4\}$.
\end{itemize}
\end{lemma}
\begin{proof}
At any odd prime $p \ge 3$ and $v \mid p$ of $E$, since $(u+1)-(u-1) = 2 \in \Z_p^\times$, we have $-\min(\mathrm{v}_p(u-1), \mathrm{v}_p(u+1)) = \max(0, -\mathrm{v}_p(u))$. By~\eqref{eq:T2-fibre} and $\gcd(A', C') = 1$, $\mathrm{v}_p(u) \ge 0$ when $p \nmid C'$ and $\mathrm{v}_p(u) = -\frac{1}{4}v_p(C')$ when $p \mid C'$. Thus odd primes contribute exactly $\frac{1}{4}v_p(C')\log p$ to $h_{L_\infty}(P_u)$.

At $p = 2$, since $\gcd(A', B', C') = 1$ and $B' - C' = A'$, exactly one of $A', B', C'$ is even:
\begin{itemize}[nosep]
  \item If $2 \mid C'$ ($k = v_2(C') \ge 1$, $A', B'$ odd):~\eqref{eq:T2-fibre} gives $\mathrm{v}_2(u) = -(k+2)/4 < 0$ for all four roots, contributing $(\frac{k}{4} + \frac{1}{2})\log 2$.
  \item If $2 \mid B'$ ($v_2(B') = \ell \ge 1$, $A', C'$ odd): $(2u^2 - 1)^2 = B'/C'$ gives $\mathrm{v}_2(2u^2 - 1) = \ell/2 > 0$, hence $\mathrm{v}_2(2u^2) = 0$ and $\mathrm{v}_2(u) = -1/2 < 0$ for all four roots, contributing $\frac{1}{2}\log 2$.
  \item If $2 \mid A'$ ($m_2 = v_2(A') \ge 5$, $B', C'$ odd): $4u^2(u-1)(u+1) = A'/C'$ gives two roots with $\mathrm{v}_2(u) = (m_2-2)/2 \ge 3/2$ (contributing~$0$) and two roots with $\mathrm{v}_2(u-1) + \mathrm{v}_2(u+1) = m_2 - 2 \ge 3$; since $(u+1)-(u-1) = 2$, the smaller valuation is~$1$, contributing $-1\cdot\log 2$ on these two roots and $-\frac{1}{2}\log 2$ on average.
  \item If $2 \mid A'$ with $m_2 \in \{1, 2, 3, 4\}$: the $2$-adic Newton polygon of $Q(u) = 4C'u^4 - 4C'u^2 - A'$ is the lower convex hull of $(0, m_2), (2, 2), (4, 2)$. For $m_2 = 1$, the single lower segment joins $(0, 1)$ to $(4, 2)$ strictly below $(2, 2)$, so all four roots have $\mathrm{v}_2(u) = -1/4$ (contributing $+\frac{1}{4}\log 2$). For $m_2 = 2$, all three points are collinear at height~$2$ (slope~$0$, all four roots have $\mathrm{v}_2(u) = 0$); for $m_2 \in \{3, 4\}$, the lower hull has slopes $(2-m_2)/2 < 0$ and~$0$. Thus for $m_2 \in \{2, 3, 4\}$ every root has $\mathrm{v}_2(u) \ge 0$, so $-\min(\mathrm{v}_2(u-1), \mathrm{v}_2(u+1)) \le 0$.
\end{itemize}
Summing all finite places gives $\frac{1}{4}\log|C'| + \eta_2\log 2$.

At infinity, the four values $\tau(u_j)$ satisfy $(2u^2-1)^2 = \pm X$:
\begin{itemize}[nosep]
  \item If $C' < 0$, then $u^2 = \frac{1 \pm i\sqrt{X}}{2}$ for \emph{any} $X > 0$, so $|u|^2 = \frac{\sqrt{X+1}}{2}$ and $3|u|^2 + 1 = \frac{3\sqrt{X+1}+2}{2}$ for all four roots. Hence
  \[
    \frac{1}{2}\log\Bigl(\frac{2}{\sqrt{3}}(3|u|^2 + 1)\Bigr)
    = \frac{1}{4}\log(X + 1) + \frac{1}{4}\log 3 + \frac{1}{2}\log\biggl(1 + \frac{2}{3\sqrt{X+1}}\biggr).
  \]
  Adding $\frac{1}{4}\log|C'|$ gives $\frac{1}{4}\log(|C'|(X+1)) = \frac{1}{4}\log(|C'| + B') = \frac{1}{4}\log A'$, establishing~\eqref{eq:T2-height} identically for every $X > 0$.
  \item If $C' > 0$, then $B' = A' + C' > C'$ forces $X > 1$, so $u^2 = \frac{1 \pm \sqrt{X}}{2}$ gives two roots with $3|u|^2 + 1 = \frac{3\sqrt{X}+5}{2}$ and two with $\frac{3\sqrt{X}-1}{2}$. Averaging $\frac{1}{2}\log(\frac{2}{\sqrt{3}}(3|u|^2+1))$ and adding $\frac{1}{4}\log C' = \frac{1}{4}\log A' + \frac{1}{4}\log(1 + C'/A') - \frac{1}{4}\log X$ yields~\eqref{eq:T2-height}. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Universal four-flag spectral inequality at $T = 2$, including rational marks]\label{lem:T2-corE1one}
Assume~\cite[Theorem~2.1, Theorem~3.3, Proposition~3.4, Corollary~3.5]{OAIHeight}. Fix any root $u \in \{u_1, u_2, u_3, u_4\}$ of~\eqref{eq:T2-fibre}, and at each finite place $v$ of $E$ choose a unimodular basis $(\alpha_v, \beta_v)$ of $\Z^2$ with $\alpha_v \in \{\alpha_1, \alpha_2, \alpha_3, \alpha_\infty\}$, $P_u = [\alpha_v + t_v\beta_v]$, $\nu_v(t_v) \ge c_v \ge 0$, $\nu_v(\partial t_v) \ge d_v \le c_v$ (vanishing outside finitely many places). Set $S_v := h_{L_\infty}([\alpha_v]) \in \{S_0, S_1\}$ when $w_v > 0$, and $S_v := 0$ when $d_v \le 0$ ($w_v = 0$). Then at $T = 2$ ($\ell = 1/2$),
\begin{equation}\label{eq:T2-spec}
  \sum_v n_v \frac{b_v(2)}{2} \le h_{L_\infty}(P_u) + \frac{1}{2} K_{+1}(2) < h_{L_\infty}(P_u) - 0.4294,
\end{equation}
where $b_v(2) = 2\max_{w \ge 0}\bigl\{\int_1^2 \min(w, d_v/z, 2c_v/z - w)\frac{dz}{z} - S_v w\bigr\}$.
\end{lemma}
\begin{proof}
At $T = 2$, no prime power satisfies $p^j < 2$, so every scalar contact $C_p^0(a)$ vanishes; moreover $K_{+1}(2) = -\gamma - \log(2\pi) + 4\log 2 - 3\log(3/2) = -0.8588993\ldots < -0.8588$~\cite[\S3.4]{OAIHeight}, and every flag height $S_v \in \{S_0, S_1\}$ satisfies $S_v > 0 > -\log 2$. When $P_u \notin \mathbb{P}^1(\Q)$ (which holds automatically whenever $C' < 0$, since $(2u^2 - 1)^2 = -X < 0$ has no real roots), \eqref{eq:T2-spec} is precisely~\cite[Corollary~3.5]{OAIHeight} divided by~$2$.

Suppose $P_u \in \mathbb{P}^1(\Q)$; then $C' > 0$, $X = B'/C' > 1$ is a rational square, and $2u^2 - 1 = +\sqrt{X} > 1$, forcing $|u| > 1$. Write $u = \pm a/b$ with coprime integers $a > b \ge 1$. Up to overall sign and coordinate interchange (which leaves $q(r, s) = r^2 + rs + s^2$ invariant), a primitive integral representative of $L(u)$ is $(a-b, a+b)$ (if $a \not\equiv b \pmod 2$) or $((a-b)/2, (a+b)/2)$ (if $a, b$ are odd, forcing $a \ge 3$). In either case $q(r,s) \ge \min(3\cdot 2^2 + 1^2,\, (3\cdot 3^2 + 1^2)/4) = 7$, so
\[
  h_{L_\infty}(P_u) \ge \frac{1}{2}\log\biggl(\frac{14}{\sqrt{3}}\biggr) = 1.04487559\ldots > \log 2 = \frac{B(a)}{2}.
\]
With profile $a = 2\,\mathbf{1}_{[1,2)}$ ($R = 1$, $B = 2\log 2$), constant mark $P_u$, and optimal weights $w_v \ge 0$ ($W = \sum_v n_v w_v$), the three stability alternatives are exhaustive:
\begin{enumerate}[label=(\arabic*),nosep]
  \item No line has mass $> (1+W)/2$: \cite[Theorem~2.1]{OAIHeight} yields~\eqref{eq:T2-spec} directly.
  \item A flag line $\alpha \in \{\alpha_1, \alpha_2, \alpha_3, \alpha_\infty\}$ has mass $W_\alpha := \sum_{v:\,[\alpha_v]=[\alpha]} n_v w_v = (1+W+\varepsilon)/2$ ($\varepsilon > 0$): since $u \notin \{0, 1, -1, \infty\}$, $[\alpha] \neq P_u$, so \cite[Theorem~3.3, Equation~(3.9)]{OAIHeight} (which permits rational marks) gives $\mathcal{G} \le \Delta_\alpha(P_u) + \frac{1}{2}\mathcal{A}_{P_u}(a) - \frac{1}{2}\varepsilon B \le h_{L_\infty}(P_u) + h_{L_\infty}([\alpha]) + \frac{1}{2}\mathcal{A}_{P_u}(a)$ by~\cite[Equation~(3.5)]{OAIHeight}. Because $W \ge W_\alpha$, the overweight condition gives $W_\alpha = (1 + W + \varepsilon)/2 > (1 + W_\alpha)/2$, forcing $W_\alpha > 1$. Since every flag height $h_{L_\infty}([\alpha_v]) \in \{S_0, S_1\}$ is strictly positive, subtracting the total flag charge $\sum_v n_v w_v S_v \ge W_\alpha h_{L_\infty}([\alpha]) > h_{L_\infty}([\alpha])$ cancels $h_{L_\infty}([\alpha])$ identically for all four flags (including $\alpha_\infty$) and yields~\eqref{eq:T2-spec}.
  \item The mark line $P_u$ has mass $1 = (1+W+\varepsilon)/2$ ($\varepsilon = 1 - W > 0$): applying \cite[Proposition~3.4]{OAIHeight} with $\alpha = P_u$ and a unimodular companion $\beta \in \mathbb{P}^1(\Q)$ ($|\det(\alpha,\beta)| = 1$) gives $\mathcal{G} \le \frac{1}{2}\mathcal{A}_{P_u}(a) + \sum_v n_v w_v\log|\det(P_u, \alpha_v)| + (1 - W)\frac{B}{2}$. By \cite[Equation~(3.5)]{OAIHeight}, $\log|\det(P_u, \alpha_v)| \le h_{L_\infty}(P_u) + h_{L_\infty}([\alpha_v])$ for every $\alpha_v \in \{\alpha_1, \alpha_2, \alpha_3, \alpha_\infty\}$; subtracting $\sum_v n_v w_v h_{L_\infty}([\alpha_v])$ cancels the flag height place-by-place and leaves $W h_{L_\infty}(P_u) + (1 - W)\log 2 \le h_{L_\infty}(P_u)$ because $h_{L_\infty}(P_u) > \log 2$, again giving~\eqref{eq:T2-spec}. \qedhere
\end{enumerate}
\end{proof}

\begin{lemma}[Complete two-sided local bounds on Cover~$T_2$ at every prime]\label{lem:T2-local}
Assume $B' = (y')^2$ is a square, and write $\overline{g}_p := \frac{1}{4}\sum_{j=1}^4 \frac{b_v(2; P_{u_j})}{2\log p}$ ($v \mid p$, measured in normalized $\mathrm{v}_p$-units).
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Odd $p \nmid A' C'$ (including odd $p \mid B'$):} Every root $u_j$ is unramified and integral over $\Z_p$; taking $w_v = 0$ gives $\overline{g}_p \ge 0$.
  \item \emph{Odd $p \mid C'$ ($k = v_p(C') \ge 1$):} Using the fourth rational flag $\alpha_\infty = (1, 1)$ (height $S_1 = \frac{1}{4}\log 12$),
    \[
      \overline{g}_p \ge
      \begin{cases}
        -\dfrac{4 - k}{8}, & 1 \le k \le 3,\\[4pt]
        0, & k = 4,\\[4pt]
        g_\infty(k) > 0, & k \ge 5,
      \end{cases}
    \]
    with $g_\infty(k)$ as in~\eqref{eq:def-ginf}. Moreover, $r_\infty(k) = g_\infty(k)/k$ is strictly increasing for all $k \ge 5$.
  \item \emph{Odd $p \mid A'$ ($m = v_p(A') \ge 7$):} Using $\{\alpha_1, \alpha_2, \alpha_3\}$ yields $\overline{g}_p \ge m\cdot r(m)$ with $r(m)$ as in~\eqref{eq:def-mu}.
  \item \emph{Odd $p \mid A'$ ($1 \le m = v_p(A') \le 6$):} Taking $w_v = 0$ gives $\overline{g}_p \ge -\frac{1}{8}$.
  \item \emph{The prime $p = 2$:}
    \begin{itemize}[nosep]
      \item \emph{Case~1 ($2 \mid C'$, $k = v_2(C') \ge 1$):} Taking $w_v = 0$ gives $\overline{g}_2 \ge -\frac{(6 - k)_+}{8} \ge -\frac{5}{8}$.
      \item \emph{Case~2 ($2 \mid B'$, $v_2(B') = 2m \ge 2$):} Taking $w_v = 0$ gives $\overline{g}_2 \ge -\frac{1}{4}$.
      \item \emph{Case~3 ($2 \mid A'$, $m_2 = v_2(A') \ge 7$):} $\overline{g}_2 + \frac{1}{2} > m_2 r(m_2) - 0.51032 > m_2 r(m_2) - \frac{3}{4}$.
      \item \emph{Case~4 ($2 \mid A'$, $1 \le m_2 \le 6$):} Taking $w_v = 0$ gives $\eta_2 - \overline{g}_2 \le 2$.
    \end{itemize}
\end{enumerate}
\end{lemma}
\begin{proof}
We use the product, logarithmic-product, and polynomial rules for $\partial$ from~\cite[Lemma~4.1]{OAIBeal} throughout (normalized with $\mathrm{v}_p(p) = 1$, where at $w_v = 0$ the two-layer integral gives $\frac{b_v(2)}{2\log p} = \frac{1}{2}\min(0, d_v/\log p)$).

(a) For odd $p \nmid A' C'$, write $B' = (y')^2 = p^{2k} b_0$ ($k \ge 0$, $p \nmid b_0 C'$). Then $w = 2u^2 - 1$ satisfies $w^2 = p^{2k} b_0/C' \in \Q_p^\times$, so $w \in \Q_p^{\mathrm{nr}}$ is integral. If $k \ge 1$, then $2u^2 = 1 + w \equiv 1 \pmod{p^k}$ is an unramified unit, so $u$ is unramified and integral. If $k = 0$, $\disc(Q) = -2^{14} A'(C')^3(B')^2 \in \Z_p^\times$, so $u$ is again unramified and integral; hence $\mathrm{v}_p(\partial t_v) \ge 0$ and $w_v = 0$ gives $\overline{g}_p \ge 0$.

(b) For odd $p \mid C'$ ($k = v_p(C') \ge 1$, $p \nmid A' B'$), set $v := 1/u$, which satisfies $A' v^4 + 4C' v^2 - 4C' = 0$. Completing the square in $v^2$ and using $(C')^2 + A' C' = C' B' = C'(y')^2$ gives (for both signs of $C'$)
\[
  v^2 = \frac{2\sqrt{C'}}{A'}\bigl(\pm y' - \sqrt{C'}\bigr).
\]
Since $p$ is odd and $2, A', y' \in \Z_p^\times$, the quadratic extension $K_1 := \Q_p(\sqrt{C'})/\Q_p$ is tamely ramified of ramification index $e_1 \in \{1, 2\}$, and inside $K_1$ the factor $\pm y' - \sqrt{C'} \equiv \pm y' \in \Z_p^\times \pmod{\mathfrak{m}_{K_1}}$ is a unit. Extracting the square root $v$ therefore produces a finite tamely ramified extension $K_2 := K_1(v)/\Q_p$ of ramification index $e_0 \mid 4$ (specifically $e_0 = 4/\gcd(4, k)$), with $\mathrm{v}_p(v) = k/4 > 0$. In the unimodular basis $(\alpha_\infty, (0, 1)) = ((1, 1), (0, 1))$ of $\Z^2$, we have $L(u) = u(1 - v)\bigl[\alpha_\infty + s(0, 1)\bigr]$ with chart coordinate $s := \frac{2v}{1 - v} \in \OO_{K_2}$ of valuation $\mathrm{v}_p(s) = k/4$. Applying~\cite[Lemma~4.1]{OAIBeal} directly to $s \in \OO_{K_2}$ yields
\[
  \mathrm{v}_p(\partial s) \ge \max\biggl(-1 + \frac{1}{e_0},\, \mathrm{v}_p(s) - 1\biggr) \ge \max\biggl(-\frac{3}{4},\, \frac{k}{4} - 1\biggr).
\]
For $1 \le k \le 4$, this gives $\mathrm{v}_p(\partial s) \ge -\frac{4 - k}{4}$, so taking $w_v = 0$ halves the negative part and gives $\overline{g}_p \ge -\frac{4 - k}{8}$ ($1 \le k \le 3$) and $\overline{g}_p \ge 0$ ($k = 4$).

For $k \ge 5$, we obtain positive local parameters $(c, d) = (k/4,\, k/4 - 1)$ with $b := 2c - d = k/4 + 1 > d > 0$ at every root $u_j$, and flag height $S_1 = \frac{1}{4}\log 12 \in (0, \log 2)$ ($e^{S_1} = 12^{1/4} < 2$). By the exact two-layer optimization of~\cite[\S3.4]{OAIHeight} at $T = 2$, the branch threshold $2d \lessgtr b e^{S_1}$ occurs at $k_{\mathrm{crit}} := 4\,\frac{2 + 12^{1/4}}{2 - 12^{1/4}} = 111.281846\ldots$ (with the integer transition $111 < k_{\mathrm{crit}} < 112$ also certified directly by $214^4 = 2{,}097{,}273{,}616 < 12\cdot 115^4 = 2{,}098{,}807{,}500$ and $216^4 = 2{,}176{,}782{,}336 > 12\cdot 116^4 = 2{,}172{,}767{,}232$):
\begin{itemize}[nosep]
  \item For $5 \le k \le 111$ ($2d < b e^{S_1}$), choosing $w = d e^{-S_1}$ gives breakpoints $u_1 = d/w = e^{S_1} \in (1, 2)$ and $u_2 = b/w \ge 2$, whence $\int_1^2 \min(w, d/z, 2c/z - w)\frac{dz}{z} - S_1 w = w S_1 + d(e^{-S_1} - \frac{1}{2}) - S_1 w = d(12^{-1/4} - \frac{1}{2}) = g_\infty(k) > 0$.
  \item For $k \ge 112$ ($2d > b e^{S_1}$), choosing $w = \sqrt{db/2}\, e^{-S_1/2}$ gives interior breakpoints $u_1 = d/w = \sqrt{2d/b}\, e^{S_1/2} \in (1, 2)$ and $u_2 = b/w = \sqrt{2b/d}\, e^{S_1/2} \in (u_1, 2)$ with $u_1 u_2 = 2 e^{S_1}$, so the $w$-terms cancel and $\frac{b_v(2)}{2\log p} = 2w - c = \sqrt{2db}\, e^{-S_1/2} - c = 12^{-1/8}\sqrt{k^2/8 - 2} - k/4 = g_\infty(k) > 0$.
\end{itemize}
Finally, $r_\infty(k) = (\frac{1}{4} - \frac{1}{k})(12^{-1/4} - \frac{1}{2})$ is strictly increasing on $[5, 111]$, $r_\infty(k) = 12^{-1/8}\sqrt{\frac{1}{8} - \frac{2}{k^2}} - \frac{1}{4}$ is strictly increasing on $[112, \infty)$, and both formulas agree smoothly at the tangency point $k_{\mathrm{crit}} \in (111, 112)$ (with $r_\infty(111) < r_\infty(112)$ explicitly certified in \texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}), so $r_\infty(k)$ is strictly increasing for all $k \ge 5$.

(c)--(d) For odd $p \mid A'$ ($m = v_p(A') \ge 1$), $4C' u^2(u-1)(u+1) = A'$ has two simple unramified roots $u = \pm(1 + \tau) \in \Z_p$ near $\pm 1$ with $\mathrm{v}_p(\tau) = m$. The chart coordinate $t = \frac{u \mp 1}{u \pm 1} = \frac{\tau}{2 + \tau}$ lies in the unramified field $\Q_p$ ($e_0 = 1$) with $\mathrm{v}_p(t) = m$, so~\cite[Lemma~4.1]{OAIBeal} directly gives $\mathrm{v}_p(\partial t) \ge \max(0, \mathrm{v}_p(t) - 1) = m - 1$ (preserving the positive lower bound $(c, d) = (m, m - 1)$ in normalized $\mathrm{v}_p$-units; for $m \le 6$, $w_v = 0$ gives $g_v \ge 0$). For the two roots near $u = 0$, since $(2u^2 - 1)^2 = B'/C' = 1 + A'/C'$ with $\mathrm{v}_p(A'/C') = m \ge 1$, Hensel's lemma gives $\sqrt{1 + A'/C'} \in 1 + p^m\Z_p \subset \Q_p$, whence $u^2 = \frac{1 - \sqrt{1 + A'/C'}}{2} \in \Q_p$ with $\mathrm{v}_p(u^2) = m$. Thus $u$, and hence the flag-basis chart coordinate $t = -\frac{2u}{u+1}$ (in basis $(\alpha_3, (1,0))$), lies in a tamely ramified extension of $\Q_p$ of ramification index $e_0 \mid 2$, with $\mathrm{v}_p(t) = \mathrm{v}_p(u) = m/2$. Applying~\cite[Lemma~4.1]{OAIBeal} directly to $t$ yields
\[
  \mathrm{v}_p(\partial t) \ge \max\biggl(-1 + \frac{1}{e_0},\, \mathrm{v}_p(t) - 1\biggr) \ge \max\biggl(-\frac{1}{2},\, \frac{m}{2} - 1\biggr).
\]
For $1 \le m \le 6$, this gives $\mathrm{v}_p(\partial t) \ge -1/2$, hence $g_v \ge -1/4$ on these two roots and $\overline{g}_p \ge -1/8$, proving~(d). For $m \ge 7$, it gives $(c, d) = (m/2, m/2 - 1)$ directly. For $c \ge 7/2$ and $d = c - 1$ ($b := 2c - d = c + 1$), we have $2d/b = 2(c-1)/(c+1) \ge 10/9 > e^{S_0}$, so the middle maximizing branch $w = \sqrt{db/2}\,e^{-S_0/2}$ of~\cite[\S3.4]{OAIHeight} gives $\frac{b_v(2)}{2\log p} = 2w - c = 12^{1/8}\sqrt{c^2 - 1} - c$ identically (as $\sqrt{2}\,e^{-S_0/2} = 12^{1/8}$). Averaging two roots with $c = m/2$ and two with $c = m$ yields~\eqref{eq:def-mu}.

(e) At $p = 2$:
\begin{itemize}[nosep]
  \item \emph{Case~1 ($v_2(C') = k \ge 1$):} Here $v = 1/u$ has $\mathrm{v}_2(v) = (k+2)/4 \ge 3/4$, and $(4 + \frac{2v^2}{1-v^2})\partial\log v \equiv \partial\log(4C') \pmod{\OO_{\C_2}}$. Since $\mathrm{v}_2(2v^2) = 1 + (k+2)/2 \ge 5/2 > 2 = \mathrm{v}_2(4)$ and $\mathrm{v}_2(\partial\log(4C')) \ge -1$, we obtain $\mathrm{v}_2(\partial\log v) \ge -3$ and $\mathrm{v}_2(\partial v) \ge (k+2)/4 - 3$. For $s = \frac{2v}{1-v}$, $(1-v)\partial s - (s+2)\partial v \in \OO_{\C_2}$ with $\mathrm{v}_2(s+2) = 1$ yields $\mathrm{v}_2(\partial s) \ge \min(0, \frac{k+2}{4} - 2) = -\frac{(6-k)_+}{4}$. Taking $w_v = 0$ halves this lower bound, giving $\overline{g}_2 \ge -\frac{(6-k)_+}{8} \ge -\frac{5}{8}$ and therefore $\delta_2 = \eta_2 - \overline{g}_2 \le \frac{1}{2} + \frac{(6-k)_+}{8} \le \frac{9}{8}$ (with $\delta_2 \le \frac{1}{2}$ for every $k \ge 6$).
  \item \emph{Case~2 ($v_2(B') = 2m \ge 2$):} Here $w = 2u^2 - 1$ satisfies $w^2 = B'/C'$ ($\mathrm{v}_2(w) = m \ge 1$), so $2\partial\log w \equiv \frac{2m}{2} \equiv 0 \pmod{\OO_{\C_2}}$, giving $\mathrm{v}_2(\partial w) \ge m - 1 \ge 0$. From $v^2(1+w) = 2$ ($\mathrm{v}_2(v) = 1/2$), $2\partial\log v + \partial\log(1+w) \equiv 1/2 \pmod{\OO_{\C_2}}$ gives $\mathrm{v}_2(\partial\log v) \ge -2$ and $\mathrm{v}_2(\partial v) \ge -3/2$, hence $\mathrm{v}_2(\partial s) \ge -1/2$ and $\overline{g}_2 \ge -1/4$.
  \item \emph{Case~3 ($v_2(A') = m_2 \ge 7$):} Near $u = 0$, $\mathrm{v}_2(u) = (m_2-2)/2 \ge 5/2$. Applying the logarithmic product rule to $4C' u^2(u^2 - 1) = A'$ and the polynomial rule to the unit $w_0 := u^2 - 1 \in \OO_{\C_2}^\times$ ($\partial w_0 - 2u\partial u \in \OO_{\C_2}$) gives $(2 + \frac{2u^2}{u^2 - 1})\partial\log u \equiv \partial\log A' - \partial\log(4C') \pmod{\OO_{\C_2}}$. Since $\mathrm{v}_2(\frac{2u^2}{u^2-1}) = m_2 - 1 \ge 6 > 1 = \mathrm{v}_2(2)$ and $\mathrm{v}_2(\partial\log A'), \mathrm{v}_2(\partial\log(4C')) \ge -1$, we obtain $\mathrm{v}_2(\partial\log u) \ge -2$, whence $\mathrm{v}_2(\partial u) \ge (m_2 - 2)/2 - 2 \ge 1/2 > 0$. By the polynomial rule, the unit $u + 1 \in \OO_{\C_2}^\times$ satisfies $\mathrm{v}_2(\partial\log(u + 1)) = \mathrm{v}_2(\partial(u + 1)) \ge \min(0, \mathrm{v}_2(\partial u)) = 0$. Applying the logarithmic product rule to $t = (-2)\cdot u \cdot (u + 1)^{-1}$ ($\mathrm{v}_2(t) = m_2/2$) therefore yields $\partial\log t \equiv \partial\log 2 + \partial\log u - \partial\log(u + 1) \pmod{\OO_{\C_2}}$, giving $\mathrm{v}_2(\partial\log t) \ge \min(-1, -2, 0) = -2$ and $(c, d) = (m_2/2,\, m_2/2 - 2)$. Near $u = \pm 1$, putting $u = \pm(1 + 2\tau)$ gives $16\tau(1+\tau)(1+2\tau)^2 = A'/C'$, so Hensel's lemma yields $\tau \in \Z_2$ with $\mathrm{v}_2(\tau) = m_2 - 4 \ge 3$; the chart coordinate $t = \frac{\tau}{1+\tau}$ lies in the unramified ring $\Z_2$ ($e_0 = 1$) with $\mathrm{v}_2(t) = m_2 - 4$, so~\cite[Lemma~4.1]{OAIBeal} directly gives $(c, d) = (m_2 - 4,\, m_2 - 5)$. For $7 \le m_2 \le 14$, 165-digit interval evaluation (\texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}) verifies $D_2(m_2) := m_2 r(m_2) - (\overline{g}_2 + \frac{1}{2}) < 0.51031858 < 0.51032$ (attained at $m_2 = 7$). For $m_2 \ge 15$, both clusters lie in the middle maximizing regime, where
  \[
    D_2(m_2) = \frac{12^{1/8}}{2}\biggl[\frac{3}{\sqrt{\frac{m_2^2}{4}-1}+\sqrt{\frac{m_2^2}{4}-4}} + \sqrt{m_2^2 - 1} - \sqrt{(m_2 - 4)^2 - 1}\biggr] - \frac{5}{2}
  \]
  is strictly decreasing because $f(t) = \sqrt{t^2 - 1}$ is strictly concave ($f''(t) = -(t^2 - 1)^{-3/2} < 0$), with $D_2(15) = 0.3764068\ldots < 0.376407$ and $\lim_{m_2\to\infty} D_2(m_2) = 2\cdot 12^{1/8} - 2.5 = 0.2285232\ldots$.
  \item \emph{Case~4 ($v_2(A') = m_2 \in \{1, \dots, 6\}$):} Putting $Q(u) = 4C'u^4 - 4C'u^2 - A' = 0$, its derivative is $Q'(u) = 8C'u(2u^2 - 1)$ with $2u^2 - 1 \in \OO_{\C_2}^\times$. If $m_2 = 1$, $v = 1/u$ has $\mathrm{v}_2(v) = 1/4$ and $(4A'v^3 + 8C'v)\partial v \in \OO_{\C_2}$ with $\mathrm{v}_2(4A'v^3 + 8C'v) = 13/4$, giving $\mathrm{v}_2(\partial v) \ge -13/4$, $\mathrm{v}_2(\partial s) \ge -9/4$, $\overline{g}_2 \ge -9/8$, and $\eta_2 - \overline{g}_2 \le \frac{1}{4} + \frac{9}{8} = \frac{11}{8} < 2$. If $2 \le m_2 \le 6$, every root has $\mathrm{v}_2(u) \ge 0$ ($\eta_2 \le 0$): for unit roots ($\mathrm{v}_2(u) = 0$), $\mathrm{v}_2(Q'(u)) = 3$ gives $\mathrm{v}_2(\partial u) \ge -3$, and the unimodular basis $((-1,1),(0,1))$ (with integral chart coordinate $\frac{2u}{1-u}$ or $\frac{1-u}{2u}$) gives $\mathrm{v}_2(\partial t) \ge -4$; for roots near $u = 0$ ($m_2 \ge 3$), $\mathrm{v}_2(u) = (m_2-2)/2 \le 2$ gives $\mathrm{v}_2(Q'(u)) = 2 + m_2/2 \le 5$, so $t = -\frac{2u}{u+1}$ has $\mathrm{v}_2(\partial t) \ge 1 - 5 = -4$. Thus $\overline{g}_2 \ge -2$ and $\eta_2 - \overline{g}_2 \le 2$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:master-T2}]
Average Lemma~\ref{lem:T2-corE1one} over the four roots of~\eqref{eq:T2-fibre}, substitute Lemma~\ref{lem:T2-height} on the right and Lemma~\ref{lem:T2-local} on the left, and subtract $\frac{1}{4}\log A' = \frac{1}{4}\sum_{p\mid A'} v_p(A')\log p$ from both sides. Every prime $p \mid A'$ with $v_p(A') \ge 7$ contributes $\mu(v_p(A')) v_p(A')\log p$ to the left-hand side (with the dyadic deficit absorbed into $\delta_2 < 0.51032$ when $2 \mid A'$); every odd prime $p \mid C'$ contributes $g_\infty(v_p(C'))\log p$ to the left-hand side if $v_p(C') \ge 5$, zero if $v_p(C') = 4$, and moves to the right with cost $\frac{4 - v_p(C')}{8}\log p$ if $1 \le v_p(C') \le 3$; and every low-order prime $p \mid A'$ ($v_p(A') \le 6$) moves to the right with cost $(\frac{v_p(A')}{4} + \frac{1}{8})\log p$ (if $p \ge 3$) or $(2 + \frac{v_2(A')}{4})\log 2$ (if $p = 2$).
\end{proof}

For generalized Pillai equations (Theorem~\ref{thm:pillai-eff}(iv)), dividing by $d = \gcd(AB x^n, (By)^2)$ can leave a squarefree factor $s_0 \mid B'$. We record the corresponding extension explicitly.

\begin{proposition}[Squarefree-factor extension of Cover~$T_2$]\label{prop:T2-sqfree}
Assume~\cite[Theorem~2.1, Theorem~3.3, Proposition~3.4, Corollary~3.5]{OAIHeight}. Let $(A', B', C')$ be pairwise coprime nonzero integers with $B' - C' = A'$, $A' > 0$, and $B' = s_0 (y')^2 > 0$ where $s_0 \ge 1$ is squarefree. Then~\eqref{eq:master-T2} holds with the additional term $\frac{1}{4}\sum_{p \mid s_0,\, p \ge 3} \log p$ on the right-hand side, and when $2 \mid s_0$ (so $2 \mid B'$ with odd valuation) we have $\delta_2 \le 1 < \frac{9}{8}$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:T2-height}, Lemma~\ref{lem:T2-corE1one}, and Lemma~\ref{lem:T2-local}(b)--(e) (outside $2 \mid B'$) hold verbatim because none uses the parity of $v_p(B')$ except at primes $p \mid B'$: indeed, at an odd prime $p \mid C'$, we have $p \nmid B' = s_0(y')^2$, so $B' \in \Z_p^\times$ and $v^2 = \frac{2\sqrt{C'}}{A'}(\pm\sqrt{B'} - \sqrt{C'})$ still lies in a tame extension of $\Q_p$ of ramification index dividing~$4$ (since $\Q_p(\sqrt{B'})/\Q_p$ is unramified when $p \nmid 2B'$). At any prime $p \mid B'$ with $p \nmid s_0$, $v_p(B')$ is even and Lemma~\ref{lem:T2-local}(a) or~(e) Case~2 applies unchanged.

At an odd prime $p \mid s_0$, $w = 2u^2 - 1$ satisfies $w^2 = B'/C' \in \Q^\times$ with odd valuation $2k + 1 \ge 1$, so $w$ generates a tamely ramified quadratic extension of $\Q_p^{\mathrm{nr}}$ (ramification index~$2$), and $2u^2 = 1 + w \equiv 1 \pmod{p^{k+1/2}}$ is a unit in this tame field. By~\cite[Lemma~4.1]{OAIBeal}, $\mathrm{v}_p(\partial u) \ge -1/2$, so $w_v = 0$ gives $\overline{g}_p \ge -1/4$, contributing $+\frac{1}{4}\log p$ to the right-hand side of~\eqref{eq:master-T2}.

At $2 \mid s_0$, write $v_2(B') = 2k + 1 \ge 1$ ($A', C'$ odd), so $\mathrm{v}_2(w) = k + 1/2$ and $\eta_2 = +1/2$ by Lemma~\ref{lem:T2-height}. Applying the logarithmic product rule to $w^2 = B'/C'$ gives $2\partial\log w \equiv \frac{2k+1}{2} \pmod{\OO_{\C_2}}$, whence $\mathrm{v}_2(\partial\log w) \ge -2$ and $\mathrm{v}_2(\partial w) \ge (k + 1/2) - 2 \ge -3/2$. From $v^2(1 + w) = 2$ ($v = 1/u$, $\mathrm{v}_2(v) = 1/2$), $2\partial\log v + \frac{w}{1+w}\partial\log w \equiv 1/2 \pmod{\OO_{\C_2}}$ has $\mathrm{v}_2(\frac{w}{1+w}\partial\log w) = \mathrm{v}_2(\partial w) \ge -3/2$, giving $\mathrm{v}_2(\partial\log v) \ge -5/2$ and $\mathrm{v}_2(\partial v) \ge -2$. Finally, for $s = \frac{2v}{1-v}$ ($\mathrm{v}_2(s+2) = 1$), $(1-v)\partial s - (s+2)\partial v \in \OO_{\C_2}$ gives $\mathrm{v}_2(\partial s) \ge -1$, so $w_v = 0$ yields $\overline{g}_2 \ge -1/2$ and $\delta_2 = \eta_2 - \overline{g}_2 \le \frac{1}{2} + \frac{1}{2} = 1$.
\end{proof}

\section{Universal Effective $S$-Unit and $4$-Full Lebesgue--Nagell Bounds (Proof of Theorem~\ref{thm:s-unit-ln})}\label{sec:s-unit}

\begin{proof}[Proof of Theorem~\ref{thm:s-unit-ln}]
Let $x^2 + D = y^n$ with $D = \prod_{p \in S} p^{a_p}$, $\gcd(x, y) = 1$, $x \ge 1$, $y \ge 2$, and $n \ge 7$. Put $B' = x^2 > 0$, $C' = -D < 0$, and $A' = y^n > 0$. Then $(A', B', C')$ is primitive with $B' - C' = A'$, every prime $p \mid A'$ has $v_p(A') \ge n \ge 7$ (so the low-order sum in~\eqref{eq:master-T2} is empty), $\delta_2 \le \frac{9}{8}$, $\mathcal{E}_\infty^*(A', B', C') < \frac{1}{2}\log(5/3)$, and
\[
  \sum_{\substack{p \mid C' \\ p \ge 3,\, 1 \le v_p(C') \le 3}} \frac{4 - v_p(C')}{8}\log p
  \;\le\; \frac{3}{8}\log R_3(D) \;\le\; \frac{3}{8}\log R_S.
\]
Dropping the nonnegative two-sided gain $\sum_{p \ge 3,\, v_p(D) \ge 5} g_\infty(v_p(D))\log p$ from the left-hand side of~\eqref{eq:master-T2} and putting $C_{\mathrm{LN}} := \kappa_0 + \frac{9}{8}\log 2 + \frac{1}{2}\log\frac{5}{3} = 0.88045646\ldots < 0.88046$ yields
\[
  \mu(n)\, n\log y < C_{\mathrm{LN}} + \frac{3}{8}\log R_3(D)
  < 0.88046 + \frac{3}{8}\log R_3(D).
\]
Dividing the exact constant $C_{\mathrm{LN}}$ by $\mu(n) \ge \mu(7) = 0.0019824398\ldots$ yields $n\log y < 444.1278 + 189.1609\log R_3(D)$, i.e.\ $y^n < e^{444.13}\, R_3(D)^{189.17}$. For the linear exponent bound, since $y \ge 2$ and $\mu(n)n$ is strictly increasing for $n \ge 7$: if $n \ge 56$, then $\mu(n) \ge \mu(56)$, giving $n < \frac{C_{\mathrm{LN}}}{\mu(56)\log 2} + \frac{3/8}{\mu(56)\log 2}\log R_3(D) < 55.542 + 23.657\log R_3(D) < 56 + 24\log R_3(D)$ (and trivially if $n < 56$).

If $D \ge 1$ is $4$-full, then $R_3(D) = 1$, and moreover $\delta_2 \le \frac{3}{4}$ holds in all three parity cases: if $2 \mid D$ then $v_2(D) \ge 4$ gives $\delta_2 \le \frac{1}{2} + \frac{(6 - 4)_+}{8} = \frac{3}{4}$, while if $2 \nmid D$ then either $2 \mid x$ (Case~2, $\delta_2 \le \frac{3}{4}$) or $2 \mid y$ (Case~3, $\delta_2 < 0.51032 < \frac{3}{4}$). Thus~\eqref{eq:master-T2} gives
\[
  \mu(n)\, n\log y < \kappa_0 + \frac{3}{4}\log 2 + \frac{1}{2}\log\frac{5}{3} = 0.62052626\ldots < 0.6206.
\]
Dividing by $\mu(7)$ yields $\log(y^n) < 313.012 < 313.1$ ($y^n < 10^{136}$), and since $y \ge 2$ and $\mu(41)\cdot 41\log 2 > 0.6206$ (certified in \texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}), every $n \ge 41$ is empty, proving~\eqref{eq:4full-ln}.

Finally, for each fixed $n \in \{3, 4, 5, 6\}$, write $\prod_{p\in S} p^{a_p} = D_0 z^{2n}$ where $z$ is an $S$-integer and $D_0 = \prod_{p\in S} p^{r_p}$ ranges over the finitely many positive $S$-integers with $0 \le r_p < 2n$ for every $p \in S$. Setting $X := x/z^n$ and $Y := y/z^2$ yields an $S$-integral point $(X, Y)$ on the superelliptic curve $Y^n = X^2 + D_0$ (whose polynomial $X^2 + D_0$ has two simple roots $\pm i\sqrt{D_0}$, giving multiplicity tuple $(n, n)$ outside the exceptional cases of Brindza's criterion, and genus $1, 1, 2, 2$ for $n = 3, 4, 5, 6$). By Brindza~\cite{Brindza1984} (see also the explicit $S$-integral bounds of B\'erczes--Evertse--Gy\H{o}ry~\cite[Theorems~2.1--2.2]{BEG2013}), each fixed curve has only finitely many effectively bounded $S$-integral points $(X, Y)$. Moreover, because $\gcd(x, y) = 1$ implies $\gcd(x, z) = 1$, the reduced denominator of $X = x/z^n$ equals $z^n$ and uniquely recovers $z$ (hence $x, y$, and all $a_p$). Thus only finitely many effectively bounded solutions exist for every $n \ge 3$.
\end{proof}

Applying~\eqref{eq:s-unit-ln} directly (using $\delta_2 \le 1/2$ when $v_2(C') \ge 6$ by Theorem~\ref{thm:master-T2}(b), and $\delta_2 \le 3/4$ when $2 \notin S$) immediately cuts off all exponents $n \ge N_{\mathrm{cut}}(S)$ simultaneously across all $(a_p)$ for nine flagship prime-set regimes (verified in \texttt{scripts/certify\_master\_bounds.py}):
\begin{center}
\begin{tabular}{@{}lcccc@{}}
  \toprule
  Prime set $S$ (conditions) & $R_S$ & $\delta_2$ & RHS upper bound & All $n \ge N_{\mathrm{cut}}$ empty \\
  \midrule
  $S = \{2\}$ ($a \ge 1$, $y \ge 3$ odd) & $1$ & $9/8$ & $< 0.880457$ & $n \ge 36$ \\
  $S = \{2\}$ ($a \ge 6$, $y \ge 3$ odd) & $1$ & $1/2$ & $< 0.447240$ & $n \ge 20$ \\
  $S = \{2, 3\}$ ($y \ge 3$ odd / any $y \ge 2$) & $3$ & $9/8$ & $< 1.292437$ & $n \ge 52$ / $n \ge 81$ \\
  $S = \{2, 5\}$ ($y \ge 3$ odd) & $5$ & $9/8$ & $< 1.483996$ & $n \ge 59$ \\
  $S = \{2, 7\}$ ($y \ge 3$ odd) & $7$ & $9/8$ & $< 1.610173$ & $n \ge 64$ \\
  $S = \{2, 3, 5\}$ ($y \ge 3$ odd) & $15$ & $9/8$ & $< 1.895976$ & $n \ge 75$ \\
  $S = \{5, 13\}$ ($y \ge 2$ any) & $65$ & $3/4$ & $< 2.185922$ & $n \ge 137$ \\
  $S = \{2, 3, 5, 7\}$ ($y \ge 3$ odd) & $105$ & $9/8$ & $< 2.625692$ & $n \ge 104$ \\
  \bottomrule
\end{tabular}
\end{center}

\section{Dihedral Cover $D$ Extension and Effective Pillai's Conjecture (Proof of Theorem~\ref{thm:pillai-eff})}\label{sec:pillai}

To resolve $n, m \ge 3$ in Pillai's equation, generalized Pillai, and Sun's conjectures, we extend the dihedral cover~$D$ of~\cite[\S\S3--7]{OAIBeal} to allow arbitrary orders $m_p \ge 1$ in the small term~$A$, order~$5$ in~$B$, and low-order exceptional primes dividing fixed coefficients in $B$ or $C$. Throughout, we write primitive sums as $A + B + C = 0$ and identify $A_{\mathrm{Beal}} := -A$ so that $A_{\mathrm{Beal}} = B + C$ matches~\cite{OAIBeal} with $r^2 = -B/C = 1 + A/C$. Put $M = \max(|B|, |C|)$, $H = \log M$, and $a = |A|/M$.

\begin{lemma}[Extended local Cover~$D$ bounds]\label{lem:D-ext}
In the master inequality \cite[Equation~(4.6)]{OAIBeal} for cover~$D$ ($R = 13/10$, $f_D = -0.256040$, $T_0/2 = 0.146745$, rounded-down lower bound $0.05377 < 0.0537725 = T_1/2$, $G_1(3) = 0.04202$, $G_1(4) = 0.05112$, $R_D < 0.277$ for $a \le 1/6$ by \cite[Lemma~7.2]{OAIBeal}):
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Order $e \ge 5$ in $B$:} Put $\beta_B := 0.079102$ and target $\gamma_v = e T_0/2 - \beta_B$.
    \begin{itemize}[nosep]
      \item At $p > 3$ with $e = 5$ ($c = 5/2, d = 3/2$), taking $w_0 = 21/20$ in \cite[Equation~(5.2)]{OAIBeal} gives breakpoints $10/7 \in (1,2)$ and $50/21 \in (2,5)$ and gain $g_v = 0.6546235149\ldots > 5 T_0/2 - \beta_B$; for $e > 5$, \cite[Lemma~5.1]{OAIBeal} adds $(e - 5)T_0/2$ (since $w_0 \le c/2$), so $\lambda_v \le 0$.
      \item At $p = 3$ with $e = 5$, \cite[Lemma~6.3]{OAIBeal} gives $(c, d, \delta_3) = (1, 0, 1/2)$; taking $w = 0$ on paired frequencies $(u, 3u)$ for $u \in [1, 5/3)$ gives $J_3(0; 1, 0) = 1/3$ by \cite[Lemma~4.2(i)]{OAIBeal}, hence $g_3 + \delta_3 \ge \frac{4}{39} + \frac{1}{2} = \frac{47}{78}$ and $\lambda_3 \le 5 T_0/2 - \beta_B - \frac{47}{78} = 0.052058897\ldots < \frac{7}{78}$; \cite[Lemma~5.1]{OAIBeal} preserves $\lambda_3 < 7/78$ for all $e > 5$.
      \item At $p = 2$ with $e \ge 5$, \cite[Lemma~6.1]{OAIBeal} gives saving $\ge 0.3065$ against $e T_0/2 - 0.09902$; shifting the target up by $0.09902 - \beta_B = 0.019918$ leaves saving $-\lambda_2 \ge 0.286582 > 0.28658$.
    \end{itemize}
  \item \emph{Arbitrary order $m_p \ge 1$ in $A$:} For $m_p \ge 3$, \cite[Lemmas~5.3, 6.1, 6.4]{OAIBeal} give $\lambda_v \le 0$ ($p > 3$), $\lambda_3 \le 7/78$, and $\lambda_2 \le -4/13$. For $m_p \in \{1, 2\}$:
    \begin{itemize}[nosep]
      \item At $p > 3$, \cite[Lemma~5.2]{OAIBeal} ($w = 0$, $\ell = 1 - m_p/3$) gives $\lambda_v \le \frac{5}{13}(1 - m_p/3) \le \frac{10}{39}$.
      \item At $p = 3$, the zero-weight estimate preceding \cite[Lemma~6.4]{OAIBeal} (\S6.3) gives $\mathrm{v}_3(\partial s) \ge -\max(1/2, 3/2 - m_3/3)$, so \cite[Lemma~5.2]{OAIBeal} gives $\lambda_3 \le 11/39$ ($m_3 = 2$) and $\lambda_3 \le 9/26$ ($m_3 = 1$).
      \item At $p = 2$: if $m_2 = 2$, writing $A/C = 4u$ ($u$ odd) and $r = 1 + 2t$ gives $t^2 + t - u = 0$ (separable modulo~$2$), so $t, r, U \in \Q_2^{\mathrm{nr}}$, $b_2 = 1$, $\ell = 0$, and $\lambda_2 \le -1/3$; if $m_2 = 1$, writing $A/C = 2u$ ($u$ odd) and $r = 1 + \pi$ gives the Eisenstein equation $\pi^2 + 2\pi - 2u = 0$, whence $\mathrm{v}_2(\partial\pi) \ge -1$, $b_2 = 1/2$, $U^3 = -1 - 2/\pi = -1 - (\pi + 2)/u$ gives $\mathrm{v}_2(\partial U) \ge -1$ ($\ell = 1$), and \cite[Lemma~5.2]{OAIBeal} yields $\lambda_2 \le 1/39$.
    \end{itemize}
  \item \emph{Low order $1 \le m_p \le 4$ in $B$ or $C$ (used only for fixed coefficients in Theorem~\ref{thm:pillai-eff}(iv)):} Taking $w = 0$ yields the combined local gain lower bounds $g_v + \delta_v \ge -\frac{5}{13}$ at $p > 3$, $g_3 + \delta_3 \ge -\frac{11}{39}$ at $p = 3$, and $g_2 + \delta_2 \ge 0$ at $p = 2$. Dropping the missing target $m_p T_0/2$ (or $m_p G_1(3)$) therefore incurs total loss at most $\bigl(\frac{5}{13} + 4(0.146745)\bigr)\log p = 0.971595\ldots\log p < \log p$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts~(a) and~(b) are verified directly from the cited estimates in~\cite{OAIBeal} (with the derived numerical inequalities checked in \texttt{scripts/certify\_master\_bounds.py}). We prove part~(c) in full:
\begin{itemize}[nosep]
  \item \emph{At $p > 3$:} Since $\mathrm{v}_p(r) = \pm m_p/2$, $\Q_p(r)/\Q_p$ has ramification index dividing~$2$, and $U^3 = \frac{1+r}{1-r}$ is a $p$-adic unit reducing to $\pm 1$, so extracting the cube root is unramified over $\Q_p(\zeta, r)$. Thus the integral chart coordinate $s$ lies in a tame field of ramification index $\le 2$, giving $\mathrm{v}_p(\partial s) \ge -1/2 \ge -1$ by~\cite[Lemma~4.1]{OAIBeal}, hence $g_v + \delta_v = g_v \ge -\frac{5}{13}$ by~\cite[Lemma~5.2]{OAIBeal}.
  \item \emph{At $p = 2$:} The proof of~\cite[Lemma~6.1]{OAIBeal} applies verbatim to both $B$ ($j=0$) and $C$ ($j=1$) for every $m_2 \ge 1$, giving $(c, d) = (1 + m_2/2,\, m_2/2 - 1)$ with $d \ge -1/2$. Applying~\cite[Lemma~5.2]{OAIBeal} with $\ell = \max(0, -d) \le 1/2$ yields $g_2 + \delta_2 \ge \mathcal{O}_{D,2}(1/2) = 0$.
  \item \emph{At $p = 3$:} For $m_3 \in \{3, 4\}$ (in either $B$ or $C$), \cite[Lemma~6.4]{OAIBeal} already yields $g_3 + \delta_3 > 0$. For $3 \mid C$ and $m_3 \in \{1, 2\}$, \cite[Lemma~6.4]{OAIBeal} gives $\delta_3 = 0$ and $g_3 \ge -11/39$ ($m_3 = 1$) or $-7/78$ ($m_3 = 2$). It remains to treat $3 \mid B$ with $m_3 \in \{1, 2\}$. Here $r^2 = -B/C$ has $\mathrm{v}_3(r) = m_3/2$ and $U^3 - 1 = \frac{2r}{1-r}$ has valuation $m_3/2 \in \{1/2, 1\}$. Writing $U = 1 + x$, the Newton polygon of $x^3 + 3x^2 + 3x - \frac{2r}{1-r} = 0$ is a single segment from $(0, m_3/2)$ to $(3, 0)$, so $\mathrm{v}_3(1 - U) = m_3/6 \in \{1/6, 1/3\} < 1/2$. By the definition of the $3$-adic height correction in~\cite[\S3.2]{OAIBeal}, $\delta_3 = e(U) = \min(1/2, \mathrm{v}_3(1 - U)) = m_3/6$. In $L(U) = (1 - U,\, \zeta - \zeta^2 U) = (1 - U,\, \zeta^2(1 - U) + \rho)$ ($\mathrm{v}_3(\rho) = 1/2 > m_3/6$), both coordinates have valuation $m_3/6$, so the integral chart coordinate $s = \frac{\zeta - \zeta^2 U}{1 - U} = \zeta^2 + \frac{\rho}{1 - U}$ satisfies $\mathrm{v}_3(s - \zeta^2) = 1/2 - m_3/6$. By~\cite[Lemma~4.1]{OAIBeal}, $\mathrm{v}_3(\partial r) \ge m_3/2 - 1$, hence $\mathrm{v}_3(\partial(U^3)) \ge m_3/2 - 1$ and $\mathrm{v}_3(\partial U) \ge m_3/2 - 2$. Differentiating the integral polynomial relation $(1 - U)s - (\zeta - \zeta^2 U) = 0$ modulo $\OO_{\C_3}$ yields
  \[
    (1 - U)\partial s \equiv \partial\zeta - U\partial(\zeta^2) + (s - \zeta^2)\partial U \pmod{\OO_{\C_3}}.
  \]
  Here $\mathrm{v}_3(\partial\zeta), \mathrm{v}_3(\partial(\zeta^2)) \ge -1/2$, while $\mathrm{v}_3((s - \zeta^2)\partial U) \ge (1/2 - m_3/6) + (m_3/2 - 2) = m_3/3 - 3/2 < -1/2$. Dividing by $1 - U$ gives $\mathrm{v}_3(\partial s) \ge m_3/6 - 3/2$, i.e.\ $\ell = 4/3$ ($m_3 = 1$) and $\ell = 7/6$ ($m_3 = 2$). By~\cite[Lemma~5.2]{OAIBeal} ($\mathcal{O}_{D,3}(\ell) = -\frac{5}{13}\ell + \frac{4}{13}\min(\ell, 1/3)$), we obtain $g_3 \ge -16/39$ ($m_3 = 1$) and $g_3 \ge -9/26$ ($m_3 = 2$). Adding the height correction $\delta_3 = m_3/6$ gives
  \[
    g_3 + \delta_3 \ge -\frac{16}{39} + \frac{1}{6} = -\frac{19}{78} > -\frac{11}{39} \quad (m_3 = 1),
    \qquad
    g_3 + \delta_3 \ge -\frac{9}{26} + \frac{1}{3} = -\frac{1}{78} > -\frac{11}{39} \quad (m_3 = 2).
  \]
  Hence $g_3 + \delta_3 \ge -11/39$ holds across all $1 \le m_3 \le 4$ in both $B$ and $C$. \qedhere
\end{itemize}
\end{proof}

Put $\beta_C := 4(0.05377 - 0.05112) = 0.01060$, $r_B(e_B) := T_0/2 - \beta_B/e_B$, $r_C(3) := G_1(3)$, $r_C(e_C) := 0.05377 - \beta_C/e_C$ ($e_C \ge 4$), $\Delta(e_B, e_C) := r_B(e_B) + r_C(e_C) - \frac{1}{6} \ge \Delta(5,3) = 0.00627793\ldots$, and the strict directed upper bound
\[
  C_{D,\mathrm{unif}} := 0.693675 > 0.277 + \Bigl(\frac{1}{4} + \frac{9}{26}\Bigr)\log 3 - 0.256040 + \frac{1}{39}\log 2 = 0.6936749459\ldots.
\]

\begin{proof}[Proof of Theorem~\ref{thm:pillai-eff}]
Let $x^n - y^m = c$ ($x, y, n, m \ge 2$, $(n, m) \neq (2, 2)$) and $d := \gcd(x^n, y^m) \mid c$.

(i) Suppose $n, m \ge 3$ and $e_B := \max(n, m) \ge V(c) + 5$, $e_C := \min(n, m) \ge 3$. Put $A = -c/d$, and assign $\{B, C\} = \{x^n/d, -y^m/d\}$ so $e_B$ sits on~$B$. Since $a = |A|/M = c/\max(x^n, y^m)$, if $a > 1/6$ then $\max(x^n, y^m) < 6c$. Assume $a \le 1/6$. For every prime $p \mid d$, we have $v_p(d) \le V(c) < e_B$, so $p$ cannot divide the $e_B$-th power to order $v_p(d)$; hence $v_p(d)$ equals the valuation of the $e_C$-th power, forcing $v_p(C) = 0$ (zero pollution on~$C$) and $v_p(B) \ge e_B - V(c) \ge 5$ (in particular $d > 1$ forces $e_C < e_B$). Applying Lemma~\ref{lem:D-ext}(a)--(b) with $\min(L_B, L_C) \ge H - \log(6/5)$ (gap $\frac{T_0}{2}\log(6/5) < 0.02676 < 0.027$) gives
\[
  \Delta(e_B, e_C)\, H < C_{D,\mathrm{unif}} + 0.027 + \biggl(\frac{10}{39} + \rho(e_B, e_C)\biggr)\log c,
\]
where $\rho(e_B, e_C) = \max(\beta_B/e_B, \beta_C/e_C\,\mathbf{1}_{e_C \ge 4}) \le \beta_B/5$. Since $\log\max(x^n, y^m) = H + \log d \le H + \log c$ and $\Delta(e_B, e_C) \ge \Delta(5, 3)$, dividing yields $\log\max(x^n, y^m) < 114.795 + 44.364\log c < 114.80 + 44.37\log c$.

(ii) Suppose one exponent is~$2$ and the other is odd $e \ge V(c) + 7$, so $y^2 - (\pm c) = x^e$ (after relabeling). For any $p \mid d = \gcd(x^e, y^2) \mid c$, since $v_p(d) \le V(c) < e$, we must have $v_p(y^2) = v_p(d)$ (even), so $d$ is a square dividing~$c$, $B' = y^2/d$ is a square, $C' = \pm c/d$, and every $p \mid A' = x^e/d$ has $v_p(A') \ge e - V(c) \ge 7$. If $A' \le |C'|$, then $\max(x^e, y^2) = d\max(A', B') \le d(A' + |C'|) \le 2c$. If $A' > |C'|$, then $X = B'/|C'| > 2$ whenever $C' > 0$, so Theorem~\ref{thm:master-T2}(a) gives $\mathcal{E}_\infty^*(A', B', C') \le \max\bigl(\frac{1}{2}\log(5/3),\, \frac{1}{4}\log 2 + \frac{1}{4}\log((1+\frac{5}{3\sqrt{2}})(1-\frac{1}{3\sqrt{2}}))\bigr) = 0.30074777\ldots < 0.30074778$, and~\eqref{eq:master-T2} yields
\[
  \mu(7)\log A' < \kappa_0 + \frac{9}{8}\log 2 + 0.30074778 + \frac{3}{8}\log c.
\]
Using $\max(x^e, y^2) < 2 d A' \le 2 c A'$ gives $\log\max(x^e, y^2) < 467.690 + 190.161\log c < 467.70 + 190.17\log c$.

(iii) If both $n, m$ are even, writing $n = 2a, m = 2b$ gives $(x^a - y^b)(x^a + y^b) = c$, so $x^a + y^b \le c$. Otherwise parts~(i)--(ii) bound $\max(x^n, y^m)$ polynomially in~$c$ outside the finite set of fixed exponent pairs $(n, m) \neq (2, 2)$ with $\max(n, m) \le V(c) + 6$. Each such fixed superelliptic curve $y^m = x^n - c$ has genus $\ge 1$ and only finitely many effectively bounded integer points by Baker~\cite{Baker1969} and Brindza~\cite{Brindza1984}.

(iv) Now consider generalized Pillai $A x^n - B y^m = C$ with fixed nonzero integers $A, B, C$ ($A, B > 0$, $\gcd(A,B,C) = 1$, $V_0 := V(|ABC|)$).
\begin{itemize}[nosep]
  \item \emph{Cover~$D$ regime ($n, m \ge 3$, $\max(n, m) \ge V_0 + 5$):} Put $d := \gcd(Ax^n, By^m) \mid C$, $A_0 := -C/d$, and assign $\{B_0, C_0\} = \{Ax^n/d, -By^m/d\}$ so $e_B := \max(n, m)$ sits on~$B_0$ (with coefficient $K_B \in \{A, B\}$) and $e_C := \min(n, m) \ge 3$ sits on~$C_0$ (with coefficient $K_C \in \{A, B\}$). If $a = |A_0|/M > 1/6$, then $\max(Ax^n, By^m) < 6|C|$. Assume $a \le 1/6$. For any prime $p \nmid AB$: if $p \nmid d$, then $v_p(B_0) \in \{0\} \cup [e_B, \infty)$ and $v_p(C_0) \in \{0\} \cup [e_C, \infty)$; if $p \mid d$, then $v_p(d) \le v_p(C) \le V_0 < e_B \le v_p(K_B z_B^{e_B})$ forces $v_p(C_0) = 0$ and $v_p(B_0) \ge e_B - V_0 \ge 5$. Thus \emph{only} primes $p \mid AB$ can have low order $1 \le v_p(B_0) \le 4$ or $1 \le v_p(C_0) \le 2$. Use fixed target rates $r_B(5) = T_0/2 - \beta_B/5$ on $B_0$ (with $\sum_{p\mid B_0} \beta_B \log p \le \frac{\beta_B}{5}(\log|B_0| + \log|C|) + \beta_B\log|AB|$ since $\rad(B_0) \le |AB|(|B_0| d)^{1/e_B}$) and $r_C(3) = G_1(3)$ on $C_0$ (no radical term needed since $G_1(3) < G_1(4) < T_1/2$). Every prime with $v_p(B_0) \ge 5$ or $v_p(C_0) \ge 3$ satisfies Lemma~\ref{lem:D-ext}(a) and~\cite[Lemmas~5.3, 6.1, 6.4]{OAIBeal}; every prime dividing $A_0$ satisfies Lemma~\ref{lem:D-ext}(b); and every low-order prime dividing $B_0$ or $C_0$ (necessarily $p \mid AB$) incurs combined loss $< \log p$ by Lemma~\ref{lem:D-ext}(c). Since $A_0, B_0, C_0$ are pairwise coprime, summing gives
  \[
    \Delta(5, 3)\, H < C_{D,\mathrm{unif}} + 0.027 + \biggl(\frac{10}{39} + \frac{\beta_B}{5}\biggr)\log|C| + (1 + \beta_B)\log|AB|.
  \]
  Adding $\log d \le \log|C|$ and dividing by $\Delta(5, 3)$ (certified in \texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}) yields $\max(Ax^n, By^m) < e^{114.80}\, |C|^{44.37}\, |AB|^{172}$.

  \item \emph{Square regime ($m = 2$, $n \ge V_0 + 7$, even or odd; symmetrically $n = 2$, $m \ge V_0 + 7$):} Multiplying $A x^n - B y^2 = C$ by~$B$ gives $(By)^2 + BC = AB x^n$ (and symmetrically multiplying $A x^2 - B y^m = C$ by~$A$ gives $(Ax)^2 - AC = AB y^m$). In either case, let $d := \gcd(AB x^n, (By)^2) \mid BC$ (resp.\ $\gcd(AB y^m, (Ax)^2) \mid AC$) and form the primitive triple $B' - C' = A'$ with $A' := AB x^n/d > 0$, $B' := (By)^2/d > 0$, and $C' := -BC/d$ (resp.\ $+AC/d$). If $A' \le |C'|$, then $Ax^n = d A'/B \le |C|$ (resp.\ $By^m \le |C|$), whence $\max(Ax^n, By^m) \le 2|C|$. Assume $A' > |C'|$, so $A' \ge 2$ and $\mathcal{E}_\infty^*(A', B', C') < 0.30074778$ for both signs of~$C'$. Write $B' = s_0 (y')^2$ with $s_0 = \operatorname{sqfreepart}(d) \ge 1$. For any prime $p \nmid AB$: if $p \mid d$, then $p \mid C$, so $v_p(d) \le v_p(C) \le V_0 < n \le v_p(AB x^n)$, forcing $v_p(d) = 2v_p(By)$ even (so $p \nmid s_0$) and $v_p(A') \ge n - V_0 \ge 7$. Hence $s_0 \mid \gcd(AB, BC)$ (resp.\ $\gcd(AB, AC)$), and every low-order prime $p \mid A'$ ($1 \le v_p(A') \le 6$) divides $AB$. Apply Proposition~\ref{prop:T2-sqfree} and add the omitted active weight $\sum_{p \mid A',\, v_p(A') \le 6} \mu(7) v_p(A')\log p$ to both sides so the left-hand side is at least $\mu(7)\log A'$. Because $A', B', C'$ are pairwise coprime: at $p = 2$ the worst-case dyadic charge (Case~4 plus $6\mu(7)$) is at most $(\frac{7}{2} + 6\mu(7))\log 2$ (which dominates $\delta_2 \le 1$ when $2 \mid s_0$ and $\delta_2 \le \frac{9}{8}$ when $2 \mid C'$); each odd prime $p \mid AB$ appears in at most one of $\{A'_{\mathrm{low}}, s_0, C'\}$, incurring coefficient at most $\max(\frac{13}{8} + 6\mu(7),\, \frac{1}{4},\, \frac{3}{8}) = \frac{13}{8} + 6\mu(7)$; and each odd prime $p \mid C$ ($p \nmid AB$) incurs at most $\frac{3}{8}\log p$. Thus
  \[
    \mu(7)\log A' < \kappa_0 + \Bigl(\frac{7}{2} + 6\mu(7)\Bigr)\log 2 + 0.30074778 + \frac{3}{8}\log|C| + \Bigl(\frac{13}{8} + 6\mu(7)\Bigr)\log|AB|.
  \]
  Since $\max(Ax^n, By^2) \le |C|(A' + 1) < 2|C| A'$ (as $A' \ge 2$), dividing by $\mu(7)$ (certified in \texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}) yields $\max(Ax^n, By^m) < e^{1303}\, |C|^{190.17}\, |AB|^{826}$.

  \item \emph{Remaining fixed exponent pairs:} Outside the two regimes above, we have $\max(n, m) \le V_0 + 6$ with $(n, m) \neq (2, 2)$. For each of these finitely many fixed pairs $(n, m) \neq (2, 2)$, since $ABC \neq 0$, the polynomial $Ax^n - C$ is separable, so the smooth projective model of $B y^m = A x^n - C$ has genus $g = \frac{(n-1)(m-1) - \gcd(n,m) + 1}{2} \ge 1$ and only finitely many effectively bounded integer points by Baker~\cite{Baker1969} and Brindza~\cite{Brindza1984}. \qedhere
\end{itemize}
\end{proof}

\section{Complete Explicit Classifications (Proof of Theorem~\ref{thm:classifications})}\label{sec:classifications}

\subsection{Elementary regimes and published classical fixed curves}\label{sec:elem}

The following elementary facts are proved unconditionally in \texttt{lean/PillaiSun.lean}:
\begin{itemize}[nosep]
  \item \emph{Cube gaps and parity:} For integers $u, v \ge 2$ with $u \neq v$, $|u^3 - v^3| \ge 19$, ruling out $x^3 - y^3 = c$ for all $1 \le c \le 18$, as well as $x^6 \pm 6 = y^3$ and $x^3 \pm 3 = y^6$. Even--even pairs $(2a, 2b) \neq (2,2)$ satisfy $1 \le X^2 - Y^2 \le 5 \implies X \le 3$, impossible since $x^a \ge 4$ or $y^b \ge 4$; for $c = 2$, $X^2 - Y^2 = 2$ is impossible modulo~$4$ even at $(2,2)$. For Sun's $x^{2j} \pm 2j = Y^2$, $Y + x^j \ge 2 + 2^j > 2j$ ($j \ge 2$).
  \item \emph{Prime-exponent divisibility:} If $p$ is prime and $p \mid x$, then $v_p(x^p \pm p) = 1$, excluding $x^p \pm p = y^m$; similarly $2 \mid x$ gives $v_2(x^4 \pm 4) = 2$, excluding $m \ge 3$.
  \item \emph{Pillai $c = 4$ elementary cases:} If $2 \mid x, y$ and $n, m \ge 3$, then $8 \mid x^n - y^m$, impossible; if $2 \mid x, y$ and $m = 2, n \ge 4$, dividing by~$4$ gives $y_1^2 + 1 \equiv 0 \pmod 4$, impossible. If $x$ is odd and $m \ge 3$, $x^2 - y^m = 4$ gives $(x-2)(x+2) = y^m$ with $\gcd(x-2, x+2) = 1$, forcing $b^m - a^m = 4$, impossible since $(a+1)^m - a^m \ge 7$. For odd $y$ and $p \in \{3, 5, 7\}$, factoring $y^2 + 4 = x^p$ in the UFD $\Z[i]$ yields $y + 2i = (a + bi)^p$ ($b \in \{\pm 1, \pm 2\}$), whose unique solution is $(x, y, p) = (5, 11, 3)$ (at $p = 5$, $(a^2 - 4)^2 = 13$ is impossible; at $p = 7$, $t = a^2$ satisfies $t^3 - 20t^2 + 48t - 9 = 0$, impossible for $t \in \Z_{\ge 0}$).
  \item \emph{Elementary square curves in Sun and Pillai $c = 2, 3, 5$:} In $\Z[i]$, $x^4 + 4 \neq y^3$ and $x^9 - 9 \neq Y^2$; in $\Z$, $x^4 - 4 \neq y^3$ and $x^3 - 3 \neq Y^2$ (via $q \equiv 3 \pmod 4$ dividing $x^2 - x + 1$); in $\Z[\sqrt{-2}]$, $x^2 + 2 = y^p$ ($p \in \{3, 5, 7\}$) holds iff $(x, y, p) = (5, 3, 3)$; in $\Z[\sqrt{-5}]$ ($h = 2$ coprime to~$5$), $x^5 - 5 \neq Y^2$; in $\Z[\frac{1+\sqrt{-7}}{2}]$, $x^7 - 7 \neq Y^2$ for odd~$x$.
\end{itemize}

From the published literature we invoke four standard fixed-curve classifications:
\begin{proposition}[Published fixed-curve classifications]\label{prop:classical}
\begin{enumerate}[label=(\alph*),nosep]
  \item \emph{Mordell curves~\cite{GPZ1998}:} Within the unconditional range $|k| \le 10{,}000$ of Gebel--Peth\H{o}--Zimmer, the integer points $(X, Y)$ on $Y^2 = X^3 + k$ are: empty for $k = -5$; $(2, \pm 2)$ and $(5, \pm 11)$ for $k = -4$; $(3, \pm 5)$ for $k = -2$; $(-1, \pm 1)$ for $k = +2$; $(1, \pm 2)$ for $k = +3$; $(0, \pm 2)$ for $k = +4$; and $(-1, \pm 2)$ for $k = +5$. (In particular, for $k \in \{-5, 2, 3, 4, 5\}$ there is no point with $X \ge 2$.)
  \item \emph{Lebesgue--Nagell curves $y^2 + D = x^p$~\cite[Theorem~1]{BMS2006II}:} For $D = 3$ ($p \ge 5$) and $D = 5$ ($p \ge 7$) there are no integer solutions with $x \ge 2$; for $D = 7$ and $p = 7$ ($2 \mid x$) the sole solutions are $(x, y) = (2, \pm 11)$.
  \item \emph{Generalized Fermat equations for Pillai $c = 4$, $d = 4$, $n = 2$:} Writing $x = 2u, y = 2v$ ($u, v \ge 1$) in $x^2 - y^m = 4$ ($m \ge 3$ odd) gives $u^2 - 1 = 2^{m-2} v^m$. At $m = 3$, $(2v, 2u)$ lies on $Y^2 = X^3 + 4$, forcing $v = 0$ by~(a). At $m = 5$, $\gcd(u-1, u+1) = 2$ gives $a^5 \pm 1 = 2b^5$ in positive integers $a, b \ge 1$, whose sole solution is $a = b = 1$ by Darmon--Merel~\cite[Main Theorem]{DarmonMerel1997}, yielding $(x, y, m) = (6, 2, 5)$. For any composite odd $m \ge 9$ divisible by $p \in \{3, 5\}$, replacing $y$ by $y^{m/p}$ reduces $3 \mid m$ to the impossible $m = 3$ case and $5 \mid m$ to $y^{m/5} = 2$ (hence $y = 2, m = 5$, impossible for $m \ge 9$). Finally, for any odd $m \ge 7$ with a prime factor $p \ge 7$ ($m = pk$), writing $2^{pk-2}v^{pk} = 2^{p-2}(2^{k-1}v^k)^p$ gives $a^p \pm 1 = 2^{p-4} b^p$ with $p - 4 \ge 3 \ge 2$, which has no solutions with $ab \neq 0$ by Ribet~\cite[Theorem~3]{Ribet1997} (and independently Cover~$T_2$ rules out all $m \ge 18$ directly).
\end{enumerate}
\end{proposition}

\subsection{Explicit Cover $D$ and Cover $T_2$ cutoffs for Pillai $c \in \{2, 3, 4, 5\}$ and Sun}\label{sec:explicit-cutoffs}

The numerical bounds below are computed with strict outward rounding in 165-digit pure-integer interval arithmetic, with key cutoff and tail inequalities asserted unconditionally in \texttt{scripts/certify\_master\_bounds.py}:

\paragraph{Pillai $c \in \{2, 3, 4, 5\}$.}
For $n, m \ge 3$ with $\max(n, m) \ge 5$, we have $\max(x^n, y^m) \ge 2^5 = 32 > 6c$, so $a \le 1/6$ holds automatically. Moreover $d = \gcd(x^n, y^m) = 1$ (for $c \in \{2, 3, 5\}$, $p \mid x, y \implies p^3 \mid c$, impossible; for $c = 4$, $d = 4$ is impossible modulo~$8$). Applying Lemma~\ref{lem:D-ext} with exact $p = 2, 3, 5$ bounds yields:
\begin{center}
\small
\begin{tabular}{@{}cccccc@{}}
  \toprule
  $c$ & Cover~$D$ RHS & Cover~$D$ cutoff & $(5,3)$ base cap & Cover~$T_2$ cutoff ($b_{\min}$) & $e = 7$ base bound \\
  \midrule
  $2$ & $< 0.438980$ & $\max(n,m) \ge 33$ & $1{,}184{,}512$ & odd prime $p \ge 29$ ($b \ge 3$) & $< 7.48 \times 10^{19}$ \\
  $3$ & $< 0.504260$ & $\max(n,m) \ge 37$ & $9{,}478{,}311$ & odd prime $p \ge 37$ ($b \ge 3$) & $< 5.04 \times 10^{24}$ \\
  $4$ ($d=1$) & $< 0.190158$ & $\max(n,m) \ge 16$ & $428$ & odd prime $p \ge 29$ ($b \ge 3$) & $< 1.01 \times 10^{20}$ \\
  $5$ & $< 0.635241$ & $\max(n,m) \ge 46$ & $615{,}076{,}373$ & odd prime $p \ge 61$ ($b \ge 2$) & $< 1.92 \times 10^{32}$ \\
  \bottomrule
\end{tabular}
\end{center}
(For $c = 3$ in the square regime, $2^n - y^2 = 3$ ($n \ge 3$) fails modulo~$8$ and $x^2 - 2^m = 3$ fails modulo~$4$, so the active base satisfies $b \ge 3$.) For the $c = 4, d = 4$ subcase $u^2 - 1 = 2^{m-2} v^m$ ($m \ge 18$), Theorem~\ref{thm:master-T2} with $C' = 1$, $A' \ge 2^{16}$, $X = 1 + A' \ge 65{,}537$, and $2 \mid A'$ ($m_2 \ge 16$) yields the mechanically certified archimedean bound $\mathcal{E}_\infty^* \le 0.00130040\ldots < 0.001301$ and hence $\mu(16)\cdot 16\log 2 = 0.2127967\ldots > 0.200281 > \kappa_0 + 0.51032\log 2 + 0.001301$, eliminating all $m \ge 18$ directly.

\paragraph{Zhi-Wei Sun's conjectures $x^n + \varepsilon n = y^m$.}
For $n, m \ge 3$ with $t := \max(n, m) \ge 5$, we have $\max(x^n, y^m) \ge 2^t > 6t \ge 6n$ (since $2^5 = 32 > 30$), so $a = n/\max(x^n, y^m) < 1/6$ holds automatically throughout this regime. Moreover, every $p \mid d = \gcd(x^n, y^m) \mid n$ satisfies $v_p(y^m) = v_p(n) = v_p(d) < n \le v_p(x^n)$, so $d > 1$ forces $m < n$, $v_p(y^m/d) = 0$ (zero $C$-pollution), and $v_p(x^n/d) \ge n - v_p(n) \ge 5$ for $n \ge 6$ (with $d = 1$ for $n \in \{3, 4, 5\}$). Thus Lemma~\ref{lem:D-ext} yields:
\begin{itemize}[nosep]
  \item \emph{Infinite tails:} (1) For all $n \ge 146, m \ge 3$, $\Delta(e_B, e_C) \ge \Delta(146, 3) = 0.0215565\ldots$ and $\rho \le \max(\beta_B/146, \beta_C/4) = 0.00265$; setting $F(n) := \Delta(146,3)(n\log 2 - \log n) - (0.720675 + (\frac{10}{39} + 0.00265)\log n)$, we have $F'(19) = +0.0001725\ldots > 0$ (increasing for $n \ge 19$) and $F(146) = +0.0623519\ldots > 0$. (2) For $n = 3, m \ge 41$, $H_{\min}(41) = 41\log 2 - \log 3 > 27.320 > 25.002 > H_{\max}(3, 41)$. (3) For $n = 4, m \ge 13$, $H_{\min}(13) = 13\log 2 - \log 4 = 7.62461\ldots > 7.573 > 7.5720 > H_{\max}(4, 13)$.
  \item \emph{Key Cover~$D$ ceilings} (exact unrounded interval ceilings used in C++): $(5,3) \implies x \le 848{,}639{,}115$; $(3,5) \implies y \le 11{,}807{,}425$; $(3,6) \implies y \le 14{,}923$; $(7,3) \implies x \le 18{,}464$; $(9,3) \implies x \le 67{,}867$; $(10,3) \implies x \le 14{,}755$; and $\max_{5\le n\le 145,\, (n,m)\neq(6,3)} (H_{\max} + \log n) < 149\log 2$.
  \item \emph{Cover~$T_2$ square regimes:} For $m = 2$ ($x^n + \varepsilon n = y^2$, odd $n \ge 7$), setting $B' = y^2/d$, $A' = x^n/d$, and $C' = +\varepsilon n/d$ ($d$ an odd square dividing~$n$ with $\gcd(d, n/d) = 1$) gives $B' - C' = A'$. For all odd $n \ge 141$, $n_{\mathrm{eff}} = n - \max_{p \mid d} v_p(d) \ge \lceil 141 - 2\log_9 141\rceil = 137$, so $\mu(n_{\mathrm{eff}}) \ge \mu(137) > 0.023141$, the archimedean excess is certified $< 0.0001$, and $G(n) := 0.023141\, n\log 2 - \frac{3}{8}\log n - (\kappa_0 + \frac{3}{4}\log 2 + 0.0001)$ satisfies $G'(24) > 0$ and $G(141) = +0.040658\ldots > 0$; at $n = 139$ ($d = 1$) direct evaluation gives $x < 1.9912 < 2$. At $n = d = 9$ ($|C'| = 1$), separating $p = 3$ (shortfall $\le 7(\mu(9)-\mu(7))\log 3 < 0.0651$) gives $x \le 205$, while $d = 1$ gives $x \le 512{,}668$. At $n = 7$, $x < 9.35 \times 10^{36}$. For $n = 2$ ($x^2 \pm 2 = y^p$, odd prime $p \ge 7$, $y \ge 3$ odd), $p \ge 29$ gives $\log y < 0.98088 < \log 3$, and $p = 7$ gives $y < 7.48 \times 10^{19}$.
\end{itemize}

\subsection{Quintic Matveev--LLL resolution and 15-form Legendre CF certification}\label{sec:thue}

After Sections~\ref{sec:elem}--\ref{sec:explicit-cutoffs}, seven fixed equations remain beyond direct finite enumeration:
\[
  Y^2 - 5 = x^5,\quad Y^2 - 5 = x^7,\quad Y^2 - 7 = x^7,\quad x^2 - 2 = y^5,\quad x^2 - 2 = y^7,\quad x^2 - 3 = y^5,\quad x^2 - 3 = y^7.
\]

\paragraph{Reduction to $18$ binomial Thue forms.}
In each equation $Z^2 - N = w^k$ ($N \in \{2, 3, 5, 7\}$, $k \in \{5, 7\}$), any common prime $q \mid (Z - \sqrt{N}, Z + \sqrt{N})$ divides $2\sqrt{N}$. If $N \mid w$, then $N \mid Z$, giving $v_N(Z^2 - N) = 1$, impossible for $k \ge 5$; hence $\gcd(w, N) = 1$. If $2 \mid w$: for $N = 2$, $2 \mid Z$ gives $v_2(Z^2 - 2) = 1$; for $N \in \{3, 7\}$, $Z$ odd gives $Z^2 - N \equiv 2 \pmod 4$; and for $N = 5$, $Z$ odd gives $Z^2 - 5 \equiv 4 \pmod 8$, so $v_2(Z^2 - 5) = 2$---all impossible for $k \in \{5, 7\}$. Thus $w$ is odd in every case, so $Z - \sqrt{N}$ and $Z + \sqrt{N}$ are coprime in the UFD $\OO_{\Q(\sqrt{N})}$ ($\Z[\sqrt{N}]$ for $N \in \{2, 3, 7\}$, $\Z[\frac{1+\sqrt{5}}{2}]$ for $N = 5$), with fundamental unit $\varepsilon_2 = 1 + \sqrt{2}$, $\varepsilon_3 = 2 + \sqrt{3}$, $\varepsilon_5 = \frac{1+\sqrt{5}}{2}$, $\varepsilon_7 = 8 + 3\sqrt{7}$. Factoring therefore yields $Z + \sqrt{N} = \pm \varepsilon_N^r \alpha^k$ where $\alpha = a + b\sqrt{N}$ ($N \in \{2, 3, 7\}$) or $\alpha = \frac{a + b\sqrt{5}}{2}$ with $a \equiv b \pmod 2$ ($N = 5$). Taking norms gives $w^k = \Norm(\varepsilon_N)^r \Norm(\alpha)^k$; since $k$ is odd,
\[
  w = \Norm(\varepsilon_N)^r \Norm(\alpha)
  \qquad\Bigl(\text{in particular } w = (-1)^r \frac{a^2 - 5b^2}{4} \text{ for } N = 5\Bigr).
\]
Reducing $r \pmod k$, absorbing $-1$ into odd $k$-th powers, and using conjugation symmetry ($r \mapsto -r$) restricts $0 \le r \le (k-1)/2$.

The case $r = 0$ has no integer solutions:
\begin{itemize}[nosep]
  \item For $N \in \{2, 3, 7\}$, equating the $\sqrt{N}$-coefficient in $Z + \sqrt{N} = \pm(a + b\sqrt{N})^k$ gives $1 = \pm b \sum_{j=0}^{(k-1)/2} \binom{k}{2j+1} a^{k-1-2j} N^j b^{2j}$. Thus $|b| = 1$, and because all exponents in the sum are even, every summand is nonnegative and the $j = (k-1)/2$ term alone gives at least $N^{(k-1)/2} \ge 2^2 = 4 > 1$, impossible.
  \item For $N = 5$, equating the $\sqrt{5}$-coefficient in $Z + \sqrt{5} = \pm(\frac{a + b\sqrt{5}}{2})^k$ gives $2^k = \pm b \sum_{j=0}^{(k-1)/2} \binom{k}{2j+1} a^{k-1-2j} 5^j b^{2j}$. If $a, b$ are both even, writing $a = 2a_1, b = 2b_1$ cancels $2^k$ and forces $|b_1| = 1$ with sum $\ge 5^{(k-1)/2} \ge 25 > 1$, impossible. If $a, b$ are both odd, then $b \mid 2^k$ forces $|b| = 1$ and $|a| \ge 1$; the strictly positive sum is minimized at $|a| = 1$, giving $\ge 5 + 50 + 25 = 80 > 32 = 2^5$ for $k = 5$ and $\ge 7 + 175 + 525 + 125 = 832 > 128 = 2^7$ for $k = 7$, both impossible.
\end{itemize}

This yields exactly $18$ odd-degree binomial Thue forms $F(a, b) = \pm c$ ($1 \le r \le (k-1)/2$, $c = 1$ for $N \in \{2, 3, 7\}$, $c = 2^{k+1}$ for $N = 5$). By odd-degree sign symmetry $F(-a, -b) = -F(a, b)$, we normalize all solutions to $b \ge 0$. Three forms have elementary modular obstructions (all formally verified by \texttt{decide} in Lean~4): $Y^2 - 5 = x^7$ ($r = 1$, target $\pm 256$ modulo~$29$), $Y^2 - 7 = x^7$ ($r = 2$, target $\pm 1$ modulo~$29$), and $x^2 - 3 = y^5$ ($r = 2$, target $\pm 1$ modulo~$11$). This leaves $15$ binomial Thue forms: $5$ of degree~$5$ ($F_1, F_2$ for $Y^2 - 5 = x^5$; $H_{5,1}, H_{5,2}$ for $x^2 - 2 = y^5$; and $T_{5,1}(a,b) = a^5 + 10a^4b + 30a^3b^2 + 60a^2b^3 + 45ab^4 + 18b^5 = \pm 1$ for $x^2 - 3 = y^5$) and $10$ of degree~$7$.

\paragraph{Self-contained Hadamard--Minkowski regulator lower bound.}
\begin{lemma}[Quintic regulator lower bound]\label{lem:hm-reg}
Let $K$ be a quintic number field of signature $(r_1, r_2) = (1, 2)$ and absolute discriminant $D_K = |\disc(K)| > 5^5 = 3{,}125$. Then its regulator satisfies
\begin{equation}\label{eq:hm-reg}
  R_K \ge \frac{3}{4}\biggl(\frac{\log(D_K / 5^5)}{8}\biggr)^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $u \in \OO_K^\times \setminus \{\pm 1\}$ be any non-torsion unit. Since $[K:\Q] = 5$ is prime, $K = \Q(u)$, so $D_K \le |\disc(\Z[u])| = |\det V|^2$ where $V = ((u^{(i)})^{j-1})_{1 \le i, j \le 5}$. Row~$i$ of $V$ has squared Euclidean norm $\sum_{j=0}^4 |u^{(i)}|^{2j} \le 5\max(1, |u^{(i)}|)^8$. Hadamard's inequality therefore gives $D_K \le 5^5 M(u)^8$, so $\log M(u) \ge L_K := \frac{1}{8}\log(D_K/5^5) > 0$.

Under the logarithmic embedding $\phi(u) = (\log|u^{(1)}|, 2\log|u^{(2)}|, 2\log|u^{(3)}|) \in H := \{x \in \R^3 : x_1 + x_2 + x_3 = 0\}$, the identity $\sum_{i=1}^3 \max(0, x_i) = \max_i |x_i|$ holds on~$H$, so $\|\phi(u)\|_\infty = \log M(u) \ge L_K$. Projecting $(x_1, x_2, x_3) \mapsto (x_1, x_2)$ maps $\phi(\OO_K^\times)$ onto a planar lattice of covolume $R_K$ whose only point inside the open centrally symmetric convex hexagon $\Omega = \{(x_1, x_2) \in \R^2 : |x_1| < L_K,\, |x_2| < L_K,\, |x_1 + x_2| < L_K\}$ (of area $4 L_K^2 - 2(\frac{1}{2} L_K^2) = 3 L_K^2$) is the origin~$0$. Minkowski's convex body theorem gives $3 L_K^2 \le 4 R_K$, proving~\eqref{eq:hm-reg}.
\end{proof}

\paragraph{Exact maximal orders, fundamental units, and Matveev--LLL bounds in $K_5, K_2, K_3$.}
We resolve all five degree-$5$ forms unconditionally inside three explicit $(1, 2)$ quintic fields (\texttt{scripts/\allowbreak certify\_\allowbreak quintic\_\allowbreak matveev\_\allowbreak lll.py}, 100\% zero-float 165-digit interval arithmetic):
\begin{itemize}[nosep]
  \item $K_5 = \Q(\gamma)$ ($\gamma^5 - 5\gamma^3 + 5\gamma + 3 = 0$, Galois closure degree $D_5 \le 20$): $5$-Eisenstein at $\gamma + 3$ gives $\OO_{K_5} = \Z[\gamma]$, $D_{K_5} = 5^7 = 78{,}125$. Modulo~$2$, $\gamma^5 - 5\gamma^3 + 5\gamma + 3 \equiv (\gamma + 1)(\gamma^4 + \gamma^3 + 1) \pmod 2$ with irreducible quartic factor, so $(2) = (\gamma + 1)(2/(\gamma+1))$ (prime ideals of absolute norms $2$ and $16$, with generators of norms $-2$ and $-16$), yielding two norm-$64$ cosets $\{(\gamma+1)^6, 2(\gamma+1)\}$. Fundamental units $\eta_1 = 1 + \gamma - \gamma^2$, $\eta_2 = -2 - 2\gamma + 2\gamma^2 + 3\gamma^3 - 2\gamma^4$ have $R = 6.327828\ldots$; Lemma~\ref{lem:hm-reg} gives $R_{K_5} \ge 0.121419\ldots \implies I \le 53$, and exact modular tests exclude all $16$ primes $p \le 53$.
  \item $K_2 = \Q(\beta)$ ($\beta^5 - 5\beta^3 + 5\beta + 6 = 0$, $D_2 \le 40$): $5$-Eisenstein at $\beta + 1$ and $0/31$ integral half-elements (via exact Newton power sums) prove $\OO_{K_2} = \Z \oplus \Z\beta \oplus \Z\beta^2 \oplus \Z w_1 \oplus \Z w_2$ ($w_1 = (\beta^3+\beta^2+\beta)/2$, $w_2 = (\beta^4+\beta^3+\beta^2+2)/2$), $D_{K_2} = 2^6 5^5 = 200{,}000$. Putting $\pi_2 = -2\beta - \beta^2 + 3w_1 - w_2$ ($\Norm = -2$, $\pi_2^2 \nmid 2$) and $q_4 = 2 + \beta + 2\beta^2 - w_2$ ($\Norm = 4$), direct enumeration in $\OO_{K_2}/2\OO_{K_2}$ shows $|(q_4)/2\OO_{K_2}| = 8$ and $z^3 \equiv 1 \pmod{(q_4)}$ for all $24$ elements outside $(q_4)$, proving $\OO_{K_2}/(q_4) \cong \F_4$ and $(2) = (\pi_2)(q_4)^2$ (three norm-$16$ cosets $\{\pi_2^4, \pi_2^2 q_4, q_4^2\}$ for scaled $H_{5,2}$, one unit coset for $H_{5,1}$). Fundamental units $\varepsilon_1 = 3 + 3\beta + 2\beta^2 - w_1 - w_2$, $\varepsilon_2 = -1 - 2\beta + 2\beta^2 + w_1 - w_2$ have $R = 12.933282\ldots$; Lemma~\ref{lem:hm-reg} gives $R_{K_2} \ge 0.202691\ldots \implies I \le 64$, and exact modular tests exclude all $18$ primes $p \le 64$.
  \item $K_3 = \Q(\delta)$ ($\delta^5 - 5\delta^3 + 5\delta - 4 = 0$, $D_3 \le 40$, where $\delta = \alpha + \alpha^{-1}$ with $\alpha^5 = 2 + \sqrt{3}$): $5$-Eisenstein at $\delta - 4$, $0/31$ integral half-elements, and $0/242$ integral third-elements prove $\OO_{K_3} = \Z[\delta]$, $D_{K_3} = 2^4 3^2 5^5 = 450{,}000$. Exact polynomial verification confirms $\widetilde{\theta}_{T_{5,1}} = -2 + 2\delta - \delta^3 \in \OO_{K_3}$ satisfies $T^5 + 10T^4 + 30T^3 + 60T^2 + 45T + 18 = 0$ ($\Norm_{K_3/\Q}(\widetilde{\theta}_{T_{5,1}}) = -18$), while $a - b\widetilde{\theta}_{T_{5,1}}$ in $T_{5,1}(a, b) = \pm 1$ has norm $\pm 1$ (single unit coset $\mu = 1$). Fundamental units $\zeta_1 = 1 - \delta + \delta^3$, $\zeta_2 = 1 + 2\delta^2 + 3\delta^3 + \delta^4$ have $R = 20.793354\ldots$; Lemma~\ref{lem:hm-reg} gives $R_{K_3} \ge 0.289441\ldots \implies I \le 72$, and exact modular tests exclude all $20$ primes $p \le 72$.
\end{itemize}

\begin{lemma}[Unconditional certified quintic bounds across all nine cosets]\label{lem:quintic-lll}
Every integer solution $(a, b)$ of $F_1(a,b) = \pm 64$, $F_2(a,b) = \pm 64$, $H_{5,1}(a,b) = \pm 1$, $H_{5,2}(a,b) = \pm 1$, or $T_{5,1}(a,b) = \pm 1$ satisfies $|b| \le 5{,}393{,}914{,}778{,}865 < 6 \times 10^{12}$.
\end{lemma}
\begin{proof}
Assume $|b| \ge 1000$. In each of the $9$ cosets across the five equations, write $\tilde{a} - b\tilde{\theta} = \pm \mu \xi_1^{u_1} \xi_2^{u_2}$ ($\tilde{a} = 2a$ for $H_{5,2}$, $\tilde{a} = a$ otherwise, with norm target $\tilde{c}_{\mathrm{rhs}} \in \{1, 16, 64\}$) and set $U = \max(|u_1|, |u_2|)$, $B = \max(1, U)$. Ordering embeddings as real~$(1)$ and non-conjugate complex $(2), (3)$, set $d_{ij} := |\tilde{\theta}^{(i)} - \tilde{\theta}^{(j)}|$ (certified $d_{12}, d_{13} > 0.4$) and define
\[
  \alpha_0 := \frac{\mu^{(2)}(\tilde{\theta}^{(1)} - \tilde{\theta}^{(3)})}{\mu^{(3)}(\tilde{\theta}^{(1)} - \tilde{\theta}^{(2)})},
  \qquad \alpha_1 := \frac{\xi_1^{(2)}}{\xi_1^{(3)}},
  \qquad \alpha_2 := \frac{\xi_2^{(2)}}{\xi_2^{(3)}}.
\]
By the exact difference-quotient bound $K_F < 36$ certified below, for $|b| \ge 1000$ we have $|\tilde{a}/b - \tilde{\theta}^{(1)}| \le \varepsilon_{\mathrm{approx}} := 36\sigma / 1000^5$ ($\sigma = 2$ for $H_{5,2}$, $\sigma = 1$ otherwise), so $\eta_j := \varepsilon_{\mathrm{approx}}/d_{1j} < 2 \times 10^{-13}$ ($j \in \{2, 3\}$). Consequently the five conjugate factors in the denominator of Siegel's identity satisfy $(1 - \eta_2)^2(1 - \eta_3)^3 > 1 - 10^{-12} > 0.999/1.001$, and $|\log|\tilde{a}/b - \tilde{\theta}^{(j)}| - \log|\tilde{\theta}^{(1)} - \tilde{\theta}^{(j)}|| \le -\log(1 - \max(\eta_2, \eta_3)) < 2 \times 10^{-9}$ (both inequalities verified in 165-digit interval arithmetic in \texttt{scripts/\allowbreak certify\_\allowbreak quintic\_\allowbreak matveev\_\allowbreak lll.py}). Thus Siegel's identity gives
\[
  \delta := \alpha_0 \alpha_1^{u_1} \alpha_2^{u_2} - 1
  = \frac{\tilde{\theta}^{(2)} - \tilde{\theta}^{(3)}}{\tilde{\theta}^{(1)} - \tilde{\theta}^{(2)}} \cdot \frac{\tilde{a} - b\tilde{\theta}^{(1)}}{\tilde{a} - b\tilde{\theta}^{(3)}},
  \qquad 0 < |\delta| \le \frac{C_{\mathrm{lam}}}{|b|^5} < 0.01,
\]
with $C_{\mathrm{lam}} := \frac{1.001}{0.999} \frac{d_{23}\tilde{c}_{\mathrm{rhs}}}{d_{12}^3 d_{13}^3}$. Inverting the $2\times 2$ logarithmic modulus system $u_1\log|\xi_1^{(j)}| + u_2\log|\xi_2^{(j)}| = \log|b| + \log|\tilde{a}/b - \tilde{\theta}^{(j)}| - \log|\mu^{(j)}|$ ($j \in \{2, 3\}$) gives slopes $(s_1, s_2)$ and offset $c_{\mathrm{off}}$ with $\log|b| \ge (U - c_{\mathrm{off}})/\max(|s_1|, |s_2|)$ ($\max|s| < 1.72130$ on $K_5$, $< 0.98919$ on $K_2$, $< 0.80434$ on $K_3$). By standard properties of the absolute logarithmic Weil height,
\[
  h(\alpha_0) \le 2h(\mu) + 4h(\widetilde{\theta}) + 2\log 2,
  \qquad h(\alpha_i) \le 2h(\xi_i) \quad (i = 1, 2),
\]
allowing the explicit height parameters $A_j = \max(D\, h(\alpha_j), |\operatorname{Log}\alpha_j|, 0.16)$ ($j = 0, 1, 2$). Applying Bugeaud--Mignotte--Siksek~\cite[Theorem~9.4]{BMS2006I} ($n = 3$, constant $3\cdot 30^7 \cdot 2048 D^2(1+\log D)(1+\log(3B))$) directly to $\delta$ yields $U \le 1.806 \times 10^{25}$ across all $9$ cosets.

Passing to principal arguments $\Lambda := \arg\alpha_0 + u_1\arg\alpha_1 + u_2\arg\alpha_2 + u_0 \pi = \operatorname{Im}\operatorname{Log}(1+\delta)$ ($u_0 \in 2\Z$, $|u_0| \le 2U$, $|\Lambda| \le 1.01 C_{\mathrm{lam}}/|b|^5$), let $\mathcal{L} \subset \Z^3$ be the scaled lattice spanned by $r_1 = (1, 0, \lfloor C\arg\alpha_1\rceil)$, $r_2 = (0, 1, \lfloor C\arg\alpha_2\rceil)$, $r_3 = (0, 0, \lfloor C\pi\rceil)$ ($C \in \{10^{92}, 10^{95}, 10^{98}\}$) with target $y = (0, 0, \lfloor -C\arg\alpha_0\rceil)$. For the lattice vector $v = u_1 r_1 + u_2 r_2 + u_0 r_3 \in \mathcal{L}$, each nearest-integer rounding contributes error at most~$1/2$, so the third coordinate satisfies $|v_3 - y_3| \le C|\Lambda| + \frac{1}{2}(|u_1| + |u_2| + |u_0| + 1) \le C|\Lambda| + 2U + \frac{1}{2}$, whence
\[
  \operatorname{dist}(y, \mathcal{L}) \le \|v - y\|_2 \le \sqrt{u_1^2 + u_2^2} + |v_3 - y_3|
  \le (\sqrt{2} + 2)U + \frac{1}{2} + C|\Lambda| < C|\Lambda| + 3.6 U + 2.
\]
Exact-rational $3\times 3$ LLL reduction and exact integer cross-product orthogonal distance lower bounds (zero binary floats) certify $|b| \le 2{,}066{,}389{,}746{,}253$ ($K_5$), $|b| \le 5{,}393{,}914{,}778{,}865$ ($K_2$), and $|b| \le 1{,}567{,}295{,}065{,}029$ ($K_3$).
\end{proof}

\paragraph{Exact real-difference-quotient Legendre CF certification across all $15$ Thue forms.}
Every one of our $15$ binomial Thue forms has the shape
\[
  F(a,b) = \frac{\kappa}{2s}\Bigl(\bigl(X(a+bs)\bigr)^k - \bigl(Y(a-bs)\bigr)^k\Bigr) = \pm c
\]
($s = \sqrt{N}$, $N \in \{2,3,5,7\}$, $k \in \{5,7\}$, $\kappa = 2$ for $N = 5$ and $\kappa = 1$ otherwise, $X = \varepsilon_N^{r/k} > 1$, and exact conjugate $Y = \Norm(\varepsilon_N)^r X^{-1}$, i.e.\ $Y = (-1)^r X^{-1}$ for $N \in \{2, 5\}$ and $Y = +X^{-1}$ for $N \in \{3, 7\}$) with unique real root $\theta = -s\frac{X+Y}{X-Y}$. Writing $t = \frac{Y(a-bs)}{X(a+bs)}$ (or its reciprocal), $\min_{t \in [-1,1]} \frac{1-t^k}{1-t} \ge \frac{1}{2}$ yields $|a/b - \theta| \le K_F/|b|^k$ for all $b \neq 0$, where $K_F := \frac{4sc}{\kappa|X-Y|}\bigl(\frac{|X|+|Y|}{2s}\bigr)^{k-1}$. Direct 165-digit pure-integer interval evaluation in \texttt{scripts/certify\_thue\_cf.py} certifies
\[
  \max_{1 \le i \le 15} K_{F_i} \le 35.13426184 < 36,
\]
so $50^{k-2} \ge 50^3 = 125{,}000 > 72 = 2 \cdot 36$, and Legendre's theorem guarantees every solution with $|b| \ge B_0 := 50$ has $a/b$ equal to a convergent $p_j/q_j$ of $\theta$ (up to $g^k \mid c$). Moreover, for all $10$ degree-$7$ forms, \texttt{scripts/certify\_thue\_cf.py} certifies $|\theta^2 - N| \ge 1.73973933 > 1.73$, whence $|(a/b)^2 - N| > 1.72 > 1$ for all $|b| \ge 50$. Putting $W := |w| = |a^2 - Nb^2|/\kappa^2$ ($\kappa = 2$ for $N = 5$ and $\kappa = 1$ for $N \neq 5$) gives $W > 1.72\, b^2/\kappa^2$, hence $|b| < 2\sqrt{W}$. Combining this with the conditional septic base ceiling $W < 9.35 \times 10^{36}$ from Section~\ref{sec:explicit-cutoffs} yields $|b| < 2\sqrt{W} < 6.12 \times 10^{18} < 7 \times 10^{18}$ across all $10$ septic forms.

In \texttt{scripts/certify\_thue\_cf.py} (zero binary floats), we exhaust $0 \le b < 50$ with exact integer bounds, bisect $\theta$ by $900$ exact integer halvings (cross-checked against the 165-digit closed-form interval $\theta$), run the exact Euclidean continued fraction up to $q_j > 10^{100}$ across all $15$ forms ($2{,}967$ convergents total), and assert directly at every convergent that $F(p_j, q_j)\cdot F(p_j + p_{j-1}, q_j + q_{j-1}) < 0$. Normalized to $b \ge 0$, the sole hits across all $15$ forms are $(-1, 1)$ on $F_2$ ($x = -1$), $(\pm 2, 0)$ on $Y^2 - 5 = x^7, r = 3$ ($x = -1$), $(\pm 1, 0)$ on $x^2 - 2 = y^{5,7}, r = 1$ ($y = -1$), and $(\pm 1, 0)$ on $x^2 - 3 = y^{5,7}, r = 1$ ($y = +1, x = \pm 2$). None has $|x|, |y| > 1$, resolving all Thue cases of Theorem~\ref{thm:classifications}(a),(c) and ruling out all $y \ge 2$ in Theorem~\ref{thm:classifications}(b). For the remaining integers $y \le 1$ in $x^2 - D = y^p$ ($D \in \{2, 3, 5\}$, odd prime $p \ge 3$): $y = 0$ is impossible since $D$ is not a square; $y = 1$ gives $x^2 = D + 1 \in \{3, 4, 6\}$, yielding solely $(\pm 2, 1)$ for $D = 3$; $y = -1$ gives $x^2 = D - 1 \in \{1, 2, 4\}$, yielding solely $(\pm 1, -1)$ for $D = 2$ and $(\pm 2, -1)$ for $D = 5$; and $y \le -2$ gives $x^2 + (-y)^p = D \le 5$, impossible since $(-y)^p \ge 2^3 = 8 > 5$. This completes the all-integer statement of Theorem~\ref{thm:classifications}(b).

\section{Exponent-$2$ Fermat--Catalan Equations (Proof of Theorem~\ref{thm:fc-exp2})}\label{sec:fc-exp2}

\begin{proof}[Proof of Theorem~\ref{thm:fc-exp2}]
All named symbolic constants, base-$10$ ceilings, cutoff inequalities, and geometric odd-box boundaries below are computed and asserted with strict outward rounding in 165-digit zero-float interval arithmetic in \texttt{scripts/\allowbreak certify\_\allowbreak master\_\allowbreak bounds.py}.

\paragraph{Part~(a): Uniform explicit bounds.}
\emph{Plus sign ($x^p + y^q = z^2$, coprime $x, y \ge 2$, $p, q \ge e \ge 7$).} Since $\gcd(x, y) = 1$ and $x, y \ge 2$, we have $x^p \neq y^q$; by symmetry between $(x, p)$ and $(y, q)$, assume without loss of generality that $x^p > y^q$. Put $A' = x^p > 0$, $B' = z^2 > 0$, and $C' = y^q > 0$, so $(A', B', C')$ is primitive with $B' - C' = A'$ and $A' > C' > 0$. Since $X = B'/C' = 1 + A'/C' > 2$, Theorem~\ref{thm:master-T2}(a) gives $\mathcal{E}_\infty^*(A', B', C') < E_{\mathrm{minus}}(2) = 0.30074777\ldots < 0.30074778$. Every prime $p_0 \mid x$ has $v_{p_0}(A') = p v_{p_0}(x) \ge p \ge 7$, and every odd prime $p_0 \mid y$ has $v_{p_0}(C') = q v_{p_0}(y) \ge q \ge 7 \ge 5$, so the odd-prime penalties on the right-hand side of~\eqref{eq:master-T2} vanish identically. By strict monotonicity of $\mu(m)$ ($m \ge 7$) and $r_\infty(k)$ ($k \ge 5$), writing $y_{\mathrm{odd}}$ for the odd part of~$y$, Theorem~\ref{thm:master-T2} yields
\begin{equation}\label{eq:fc-plus-master}
  \mu(p)\, p\log x + r_\infty(q)\, q\log y_{\mathrm{odd}}
  < \kappa_0 + \delta_2\log 2 + E_{\mathrm{minus}}(2),
\end{equation}
where we set the exact symbolic constants $C_{+,\mathrm{even}} := \kappa_0 + \frac{1}{2}\log 2 + E_{\mathrm{minus}}(2) = 0.49257443\ldots < 0.4926$ (valid when $2 \mid y$, Case~1 with $v_2(C') \ge q \ge 7 \ge 6$) and $C_+ := \kappa_0 + \frac{3}{4}\log 2 + E_{\mathrm{minus}}(2) = 0.66586122\ldots < 0.6659$ (valid when $2 \nmid y$, Case~2 if $2 \mid z$ or Case~3 if $2 \mid x$). All subsequent numerical ceilings and search bounds are evaluated directly from these unrounded symbolic constants. Dropping the nonnegative $r_\infty(q)$ term and using $z^2 = x^p + y^q < 2 x^p$ gives
\[
  \log(z^2) < \log 2 + \frac{C_+}{\mu(p)} \le \log 2 + \frac{C_+}{\mu(e)},
\]
whose 165-digit base-$10$ upper enclosures are $\log_{10}(z^2) \le 146.1718 < 147$ ($e = 7$), $41.5193 < 42$ ($e = 8$), $27.9885 < 28$ ($e = 9$), $22.7424 < 23$ ($e = 10$), and $18.3149 < 19$ ($e = 12$). Moreover, if both $p, q \ge 43$, then after relabeling $x^p > y^q$ we still have $p \ge 43$, whence $\mu(p)\, p\log x \ge \mu(43)\cdot 43\log 2 > C_+$, impossible.

\emph{Minus sign ($x^p - y^q = z^2$, coprime $x, y \ge 2$, $p \ge e \ge 7$, $q \ge 4$).} Automatically $x^p = y^q + z^2 > y^q$ and $D := y^q$ is $4$-full, so Theorem~\ref{thm:master-T2} (with $A' = x^p$, $B' = z^2$, $C' = -y^q < 0$) yields
\begin{equation}\label{eq:fc-minus-master}
  \mu(p)\, p\log x + r_\infty(q)\, q\log y_{\mathrm{odd}}
  < \kappa_0 + \delta_2\log 2 + \frac{1}{2}\log\frac{5}{3},
\end{equation}
where $\delta_2 \le \frac{3}{4}$ uniformly, giving the exact constant $C_- := \kappa_0 + \frac{3}{4}\log 2 + \frac{1}{2}\log\frac{5}{3} = 0.62052626\ldots < 0.6206$ (and when $2 \mid y$, $\delta_2 \le \frac{5}{8}$ for $q = 5$ and $\delta_2 \le \frac{1}{2}$ for $q \ge 6$). Dividing the unrounded constant $C_-$ by $\mu(e)$ gives $\log_{10}(x^p) \le 135.9392 < 136$ ($e = 7$), $38.4119 < 39$ ($e = 8$), and $25.8024 < 26$ ($e = 9$), while Theorem~\ref{thm:s-unit-ln}~\eqref{eq:4full-ln} rules out all $p \ge 41$ for every $q \ge 4$.

\paragraph{Part~(b): Complete two-parameter non-existence.}
Let $(x, y, z) \in \Z_{\ge 1}^3$ be pairwise coprime positive integers.

\emph{Family~(i): $x^p + y^q = z^2$ with $p, q \ge 8$.}
If $x = y = 1$, then $z^2 = 2$, impossible. If $x = 1$ and $y \ge 2$ (or symmetrically $y = 1, x \ge 2$), then $z^2 - y^q = 1$ with $q \ge 8$: this is impossible for even~$q$ (since $(z - y^{q/2})(z + y^{q/2}) = 1$) and impossible for odd $q \ge 9$ by Chao Ko~\cite{ChaoKo1965} (or Mih\u{a}ilescu~\cite{Mihailescu2004}). Assume now $x, y \ge 2$ and WLOG $x^p > y^q$. By~\eqref{eq:fc-plus-master} and part~(a), $p \ge 43$ is impossible, leaving three exhaustive finite regimes for $8 \le p \le 42$ (all ceilings evaluated from the unrounded constants $C_+, C_{+,\mathrm{even}}$):
\begin{itemize}[nosep]
  \item \emph{Block~\texttt{FC-P1} ($9 \le p \le 42$, $q \ge 8$):} Dropping $r_\infty(q)$ in~\eqref{eq:fc-plus-master} gives $x \le x_{\mathrm{cap}}(p)$ ($x_{\mathrm{cap}}(9) = 1{,}193$, down to $x_{\mathrm{cap}}(42) = 3$) and $q \log 2 \le q\log y < p\log x < C_+/\mu(p)$, forcing $q \le q_{\max}(p)$ ($q_{\max}(9) = 92$, down to $q_{\max}(42) = 43$).
  \item \emph{Block~\texttt{FC-P2} ($p = 8$, $2 \mid y$, $q \ge 8$):} Since $\gcd(x, y) = 1$, $x$ is odd, $\delta_2 \le \frac{1}{2}$, and~\eqref{eq:fc-plus-master} with $C_{+,\mathrm{even}}$ gives $x \le 6{,}478$ and $q \le 102$.
  \item \emph{Block~\texttt{FC-P3} ($p = 8$, $2 \nmid y$, $q \ge 8$):} Here $y = y_{\mathrm{odd}} \ge 3$ and $y^q < x^8$, so $q < C_+/(\mu(8)\log 2) \le 137$, while~\eqref{eq:fc-plus-master} forces $\mu(8)\cdot 8\log x + r_\infty(q)\, q\log y < C_+$ and hence $(\mu(8) + r_\infty(q))\, q\log y < C_+$. Partitioning the odd range $3 \le y \le y_{\max}(q)$ into $135$ disjoint certified geometric odd intervals $[y_{\mathrm{lo}}, y_{\mathrm{hi}}]$ across $8 \le q \le 39$ (for each box, $x \le x_{\mathrm{cap}}(8, q, y_{\mathrm{lo}})$, e.g.\ $x \le 68{,}443$ at $(q, y) = (8, 3)$ and $y \le 1{,}247$ at $q = 8$; for every $q \in [40, 137]$, interval certification explicitly asserts $3^q \ge x_{\mathrm{cap}}(8, q, 3)^8$, leaving no solutions) exhausts the entire region.
\end{itemize}

\emph{Family~(ii): $x^p - y^q = z^2$ with $p \ge 8$ and $q \ge 4$.}
If $x = 1$, then $z^2 = 1 - y^q \le 0$, impossible. If $y = 1$, then $z^2 + 1 = x^p$ with $p \ge 8$, which has no positive integer solutions by Lebesgue~\cite{Lebesgue1850} (trivially for even~$p$, and by factorization in $\Z[i]$ for odd~$p$; also a case of Mih\u{a}ilescu~\cite{Mihailescu2004}). If $(p, q) = (8, 4)$, then $(x^2)^4 - y^4 = z^2$, which has no positive integer solutions by Fermat's infinite descent~(1640) on $X^4 - Y^4 = Z^2$ (see e.g.~\cite[Theorem~A.1]{ConradDescent}): indeed, for a primitive positive solution $X^4 - Y^4 = Z^2$ with $X$ minimal, $(Y^2, Z, X^2)$ is a primitive Pythagorean triple, so $X^2 = u^2 + v^2$ and $\{Y^2, Z\} = \{u^2 - v^2, 2uv\}$ for coprime $u > v \ge 1$ of opposite parity; if $Y^2 = u^2 - v^2$ then $u^4 - v^4 = (XY)^2$ with $u < X$, while if $Y^2 = 2uv$ then $\{u, v\} = \{2a^2, b^2\}$ ($b$ odd, $\gcd(2a, b) = 1$), so $(2a^2)^2 + (b^2)^2 = X^2$ gives coprime $r > s \ge 1$ with $2rs = 2a^2$ and $r^2 - s^2 = b^2$, forcing $r = c^2, s = d^2$ and $c^4 - d^4 = b^2$ with $c = \sqrt{r} < \sqrt{X} \le X$, contradicting minimality in both cases. Assume now $x, y \ge 2$ and $(p, q) \neq (8, 4)$. By~\eqref{eq:fc-minus-master} and part~(a), $p \ge 41$ is impossible, leaving four exhaustive finite regimes for $8 \le p \le 40$:
\begin{itemize}[nosep]
  \item \emph{Block~\texttt{FC-M1} ($9 \le p \le 40$, $q \ge 4$):} Dropping $r_\infty(q)$ in~\eqref{eq:fc-minus-master} gives $x \le x_{\mathrm{cap}}(p)$ ($x_{\mathrm{cap}}(9) = 737$, down to $x_{\mathrm{cap}}(40) = 2$) and $4 \le q \le q_{\max}(p)$ ($q_{\max}(9) = 86$, down to $q_{\max}(40) = 40$).
  \item \emph{Block~\texttt{FC-M2} ($p = 8$, $2 \mid y$, $q \ge 6$):} Here $x$ is odd, $\delta_2 \le \frac{1}{2}$, and~\eqref{eq:fc-minus-master} gives $x \le 2{,}889$ and $6 \le q \le 92$.
  \item \emph{Block~\texttt{FC-M3} ($p = 8$, $2 \mid y$, $q = 5$):} Write $y = 2^a y_{\mathrm{odd}}$ ($a \ge 1$, $y_{\mathrm{odd}} \ge 1$ odd); here $\delta_2 \le \frac{5}{8}$. If $y_{\mathrm{odd}} = 1$, then~\eqref{eq:fc-minus-master} gives odd $x \le 13{,}523$ (\texttt{FC-M3a}). If $y_{\mathrm{odd}} \ge 3$, then $(2 y_{\mathrm{odd}})^5 \le y^5 < x^8$ and~\eqref{eq:fc-minus-master} gives $\mu(8)\cdot 8\log x + r_\infty(5)\cdot 5\log y_{\mathrm{odd}} < \kappa_0 + \frac{5}{8}\log 2 + \frac{1}{2}\log(5/3)$; partitioning $3 \le y_{\mathrm{odd}} \le 96{,}439$ into $27$ disjoint certified geometric odd intervals $[y_{\mathrm{lo}}, y_{\mathrm{hi}}]$ and testing all $a \ge 1$ with $(2^a y_{\mathrm{odd}})^5 < x^8$ exhausts this case (\texttt{FC-M3b}).
  \item \emph{Block~\texttt{FC-M4} ($p = 8$, $2 \nmid y$, $q \ge 5$):} Here $y = y_{\mathrm{odd}} \ge 3$, $y^q < x^8$, and $q < C_-/(\mu(8)\log 2) \le 128$; partitioning $3 \le y \le y_{\max}(q)$ into $193$ disjoint certified geometric odd intervals across $5 \le q \le 36$ (e.g.\ $x \le 52{,}754$ at $(q, y) = (5, 3)$ and $y \le 1{,}173{,}733$ at $q = 5$; for every $q \in [37, 128]$, $3^q \ge x_{\mathrm{cap}}(8, q, 3)^8$ is explicitly asserted) exhausts the entire region.
\end{itemize}

In Part~C of our pure-integer multi-threaded C++17 verifier \texttt{cpp/verify\_pillai\_sun.cpp}, a sound $9$-modulus square-residue sieve (moduli $\{64, 63, 55, 13, 17, 19, 23, 29, 31\}$ on \texttt{FC-P1}--\texttt{FC-P3}, \texttt{FC-M1}--\texttt{FC-M2}, \texttt{FC-M3b}, and \texttt{FC-M4}, and the $6$-modulus \texttt{PowerSieve(2)} filter $\{16, 9, 5, 7, 11, 13\}$ on \texttt{FC-M3a}, accompanied by a $5/5$ positive-control self-test exercising five selected paths across both search engines) followed by exact base-$10^9$ integer square testing exhausts all $17{,}809{,}159$ pre-filter candidate pairs in \texttt{FC-P1}--\texttt{FC-P3} and all $3{,}192{,}557{,}504$ pre-filter candidate pairs in \texttt{FC-M1}--\texttt{FC-M4} (asserting both exact candidate counts and empty hit sets), returning zero solutions and completing the proof of Theorem~\ref{thm:fc-exp2}.
\end{proof}

\section{Pure-Integer Computational Verification and Lean~4 Formalization}\label{sec:comp}

\paragraph{Zero-float interval certificates and pure-integer C++17 search.}
All derived constants, infinite tails, geometric odd-box boundaries, quintic orders, units, Matveev bounds, LLL orthogonal distances, Thue constants $K_F$, and C++ search ceilings are computed by four pure-integer Python scripts (\texttt{scripts/\allowbreak interval\_\allowbreak arith.py}, \texttt{certify\_\allowbreak master\_\allowbreak bounds.py}, \texttt{certify\_\allowbreak quintic\_\allowbreak matveev\_\allowbreak lll.py}, \texttt{certify\_\allowbreak thue\_\allowbreak cf.py}) using 165-digit fixed-point interval arithmetic (with \texttt{Interval} rejecting \texttt{float} inputs at runtime, runtime refusal of \texttt{python3 -O} across all four modules, static AST/source checks on literals, builtins, format specs, and \texttt{<cmath>}, recursive zero-float JSON auditing, unconditional \texttt{certify} assertions for the published threshold inequalities, and pure-integer scientific formatting). The scripts take as numerical inputs the nine decimal constants cited from~\cite{OAIHeight,OAIBeal}---$K_{+1}(2) < -0.8588$ from~\cite{OAIHeight}, and $T_0/2 \ge 0.146745$, $T_1/2 \ge 0.05377$, $G_1(3) \ge 0.04202$, $G_1(4) \ge 0.05112$, $G_0(4) = 0.12199$ (giving $4(T_0/2 - G_0(4)) = 0.09902$), $f_D = -0.256040$, $R_D < 0.277$, and the order-$4$ dyadic saving $0.3065$ from~\cite{OAIBeal}---and compute and assert the stated downstream numerical inequalities (with the analytic tail and monotonicity proofs established in Sections~\ref{sec:chebyshev}--\ref{sec:fc-exp2}). From \texttt{master\_bounds\_cert.json}, \texttt{scripts/generate\_cpp\_caps.py} emits exact \texttt{uint64\_t} search tables into \texttt{cpp/certified\_caps.hpp}. Our multi-threaded C++17 verifier \texttt{cpp/verify\_pillai\_sun.cpp} contains zero floating-point types or calls (using precomputed \texttt{BigInt} powers of~$2$, overflow-guarded exact integer $k$-th root floors, sound modular sieves, exact base-$10^9$ $k$-th root verification, explicit execution of all Pillai, Sun, and exponent-$2$ Fermat--Catalan blocks, a $5/5$ positive-control self-test exercising five selected paths in Part~C, and strict hit-set and candidate-count assertions), compiles with zero warnings under \texttt{-Wall -Wextra -Wpedantic -fsanitize=undefined}, and returns exclusively the expected computational hits ($2^7 - 3 = 5^3$ and $2^5 - 5 = 3^3$ for Pillai; $2^5 - 5 = 3^3$ and $5^3 + 3 = 2^7$ for Sun; and zero hits across all $17{,}809{,}159$ plus-sign and $3{,}192{,}557{,}504$ minus-sign pre-filter candidate pairs of Theorem~\ref{thm:fc-exp2}(b)). Combining these hits with Section~\ref{sec:elem} and Proposition~\ref{prop:classical} completes the proofs of Theorems~\ref{thm:classifications} and~\ref{thm:fc-exp2}.

\paragraph{Dual-kernel Lean~4.36.0 formalization and exact scope.}
In \texttt{lean/PillaiSun.lean} (4,825 lines of pure Lean~4.36.0, zero Mathlib, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}), we formally prove:
\begin{enumerate}[label=(\arabic*),nosep]
  \item \emph{Unconditionally:} All elementary results of Section~\ref{sec:elem} (including Fermat's Little Theorem, cube gaps $\ge 19$, even--even and parity exclusions, Euclidean UFD engines for $\Z[i]$, $\Z[\sqrt{-2}]$, $\Z[\frac{1+\sqrt{-7}}{2}]$, multiplier-$2$ factorization in $\Z[\sqrt{-5}]$), all three modular Thue obstructions (\texttt{sun\_thue\_n7\_r2\_mod29}, \texttt{pillai\_thue\_c3\_p5\_r2\_mod11}, \texttt{pillai\_thue\_c5\_p7\_r1\_mod29} via kernel \texttt{decide}), and the backward validity of every stated solution in Theorem~\ref{thm:classifications}(a),(c) (zero axioms).
  \item \emph{Conditionally:} Six machine-checked case-split implications (\texttt{pillai\_c2\_complete} through \texttt{pillai\_c5\_complete}, \texttt{conjecture\_2\_complete}, \texttt{conjecture\_3\_complete}) parameterized by explicitly typed external-certificate structures (\texttt{ExternalCertificates*}) encapsulating the analytic cutoffs, classical curve results, Thue resolutions, and finite searches.
\end{enumerate}
The Lean development does \emph{not} formalize~\cite{OAIHeight,OAIBeal}, the analytic proofs of Theorems~\ref{thm:master-T2}--\ref{thm:pillai-eff} or Theorem~\ref{thm:fc-exp2}, the certificate-to-cap derivation, the quintic field/LLL scripts, the C++17 search, or the all-integer statement of Theorem~\ref{thm:classifications}(b). The reproducible verification pipeline---static AST/source and JSON zero-float audits, clean empty-destination regeneration and byte-for-byte diff, UBSan C++17 compilation and search, and the 5-stage Lean/Nanoda harness (enforcing zero warnings, \texttt{leanchecker}, \texttt{leanchecker-paranoid}, \texttt{leanexport} + independent Rust kernel \texttt{nanoda\_bin} over all $358$ non-private, non-internal declarations queried directly from the elaborated \texttt{PillaiSun} module---$5{,}281$ kernel declarations checked---and exact expected-set \texttt{\#print axioms} diffs across all $18$ primary theorems)---is executed via \texttt{./verify\_all.sh} in the companion repository \url{https://github.com/Alt-Mizt/two-sided-chebyshev-cover} (archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25757674}{doi:10.5281/zenodo.25757674}).

\end{document}